\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage{url}
\usepackage{cite}
\usepackage{booktabs}
\usepackage{multirow}
\usepackage{float}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\hypersetup{pdfauthor={Rafael Amichis Luengo},pdftitle={The Half-Conic Theorem},pdfsubject={Integral bases of the Neron-Severi lattices of the Fermat surfaces of degrees 6, 8, 10 and 14}}
\setlist{itemsep=0.2em,topsep=0.3em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Pp}{\mathbb{P}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\disc}{\operatorname{disc}}
\begin{document}
\begin{center}
{\LARGE\bfseries The Half-Conic Theorem\par}
\medskip
{\large Integral bases of the N\'eron--Severi lattices of the Fermat surfaces of degrees 6, 8, 10 and 14\par}
\bigskip
{\large Rafael Amichis Luengo\par}
\smallskip
{\small Madrid, Spain $\cdot$ tretoef@gmail.com $\cdot$ ORCID 0009-0008-6252-675X $\cdot$ version 3, 26 December 2026 (version 1: 10 December 2026; version 2: 12 December 2026)\par}
\end{center}

\begin{abstract}
Let $X\subset\Pp^3$ be the complex Fermat sextic surface $x_0^6+x_1^6+x_2^6+x_3^6=0$. Its Picard number is $86$, and the $108$ lines and $144$ curves of Aoki and Shioda span a sublattice $L$ of rank $86$ and index $3^{18}$ in $\NS(X)$. We show that $18$ explicit smooth elliptic quartic curves fill this gap:
\[
\NS(X)=\big\langle\,108\text{ lines},\ 144\text{ Aoki--Shioda curves},\ 18\text{ elliptic quartics}\,\big\rangle_{\Z}
\]
(the Half-Conic Theorem).
Each quartic is $\{x_k^2=Q_1(x_i,x_j),\ x_l^2=Q_2(x_i,x_j)\}$ for binary quadratic forms with $Q_1^3+Q_2^3=-(x_i^6+x_j^6)$; such pairs correspond to the pairings of the six roots of $u^6+v^6$ into three pairs with linearly dependent quadratics, and only three pairs $(Q_1,Q_2)$, over $\Q(\zeta_{12},\sqrt[3]{2})$, are needed. Under the squaring map $X\to\{y_0^3+y_1^3+y_2^3+y_3^3=0\}$ each quartic covers a conic of the Fermat cubic surface, and its class is, modulo $L$, the anti-invariant half of the pull-back of that conic. The curves were found as sections of the elliptic K3 surfaces $X/(\Z/2)^2$ obtained by dividing by two sign changes; with them these K3 surfaces reach their full N\'eron--Severi lattice, of discriminant $-108$. The proof of integral generation is a determinant identity, $|\det M|=2^{40}3^{30}=|\disc\NS(X)|$, for the lattice $M$ spanned by the $270$ curves; the lattice statements are checked in Lean~4 with Mathlib; the intersection numbers of the lines and Aoki--Shioda curves are computed exactly in characteristic $0$, and those of the quartics as intersection lengths modulo a prime of good reduction, which equal them by specialization.

Version 2 adds the Fermat surface of degree $10$. There the $300$ lines and the $480$ Aoki--Shioda curves of types (i) and (iii-b) span a sublattice of rank $362=\rho$ and index $5^{90}$, and the gap is filled by the $1500$ images, under the symmetries of the surface, of one smooth curve $W$ of degree $8$ and genus $9$ defined over $\mathbb{Q}(\sqrt[5]{2},i)$. $W$ is half of the pull-back, under $y_i=x_i^2$, of a binodal plane quartic of the Fermat quintic surface, residual to a line in a plane through it; applied to the Fermat cubic surface, the same recipe produces genus-$1$ quartics of the sextic that, with $L$, also generate $\NS(X_6)$. The proof is again a determinant identity, $|\det M'|=2^{320}5^{222}=|\disc\NS(X_{10})|$ for the lattice $M'$ spanned by all these curves, whose lattice part is checked in Lean 4 in a second project ($223$ files, $1\,340$ theorems, no \texttt{sorry}). The discriminant of $\NS(X_{10})$ is not taken from the literature: we computed it from Pham's description of the homology of the affine part, by two independent programs.

Version 3 adds the Fermat surfaces of degrees $8$ and $14$, where the lines do not span $\NS\otimes\Q$ either. On $X_8$ ($\rho=176$) the $192$ lines and the $512$ images, under the diagonal group $\mu_8^4/\mu_8$, of one smooth curve $C$ of degree $8$ and genus $9$ generate $\NS(X_8)$ over $\Z$; no Aoki--Shioda curve is needed. $C$ is one of the two halves into which the symmetric quadric $Q_t=\sum x_i^2+t\sum_{i<j}x_ix_j$, $t^4-4t^3+8t^2-8t+2=0$, cuts $X_8$, and it is defined over a field of degree $8$ ramified only at $2$. The proof is the identity $|\det|=2^{300}=|\disc\NS(X_8)|$ for the lattice of these $704$ curves. On $X_{14}$ ($\rho=806$) the $588$ lines, the $672$ Aoki--Shioda curves of types (i) and (iii-b), the images of $W_{14}=\{\sum x_i^2=0,\ \sum x_i^4=2x_0x_1x_2x_3\}$ and the images of one complete intersection $D$ of a quartic and a sextic, of degree $24$, defined over $\Q(\zeta_{28},2^{1/7})$, generate $\NS(X_{14})$ over $\Z$. $W_{14}$, a curve of the type of Aoki's 1987 cycles and half of the pull-back of a plane quartic of the Fermat septic surface, supplies the $48$ Hodge characters that the lines and Aoki--Shioda curves do not reach; $D$ closes the remaining quotient $(\Z/7)^{144}$ through a generation criterion for modules over $\F_7[G]$. The steps for degrees $8$ and $14$ are machine computations (exact identities in characteristic $0$, intersection numbers modulo primes of good reduction, lattice and module computations), each done by the team and repeated by an independent AI cold reader with its own code; where the two used different primes, the numbers printed are the reader's. For degrees $8$ and $14$ the finite algebra of the proof is certified in a third Lean~4 project (\S\ref{sec:ver8}, \S\ref{sec:ver14}).
\end{abstract}

\section{Introduction}

For $m\ge1$ let $X_m\subset\Pp^3(\C)$ be the Fermat surface $x_0^m+x_1^m+x_2^m+x_3^m=0$. Its N\'eron--Severi lattice is a classical test case for the theory of algebraic cycles \cite{Sh79,Sh82,AS83}. For $m\ge3$ the surface contains exactly $3m^2$ lines. Their classes span $\NS(X_m)\otimes\Q$ if and only if $m\le4$ or $\gcd(m,6)=1$ \cite{Sh82} (see \cite[\S3]{SSvL}), and in that case they generate $\NS(X_m)$ over $\Z$: Sch\"utt, Shioda and van Luijk proved this for $m\le100$ \cite{SSvL}, and Degtyarev for every such $m$ \cite{Deg15}. When $2$ or $3$ divides $m$ the lines do not suffice even rationally. Aoki and Shioda \cite{AS83} constructed further explicit curves, which together with the lines generate a major part of $\NS(X_m)$ over $\Q$; in the note \cite{AS10} they recall the two problems posed in \cite{AS83}: (i) to find curves generating over $\Q$ the exceptional part of $\NS(X_m)$, and (ii) \emph{to find generators of the N\'eron--Severi group over $\Z$}. We answer (ii) for $m=6$, the smallest degree divisible by both $2$ and $3$.

Write $X=X_6$. Its Picard number is $\rho(X)=86=h^{1,1}(X)$ \cite{Sh82,ABB}, and Auel, B\"ohning and von Bothmer computed $\disc\NS(X)=-2^{40}3^{30}$ \cite[Remark~3.5]{ABB}. The $108$ lines span a lattice of rank $62$ whose elementary divisors are those printed by Aljovin, Movasati and Villaflor \cite[Table~1, row $(2,6)$]{AMV}. Together with the $144$ curves of Aoki and Shioda of the form \eqref{eq:AS} below they span a lattice $L$ of rank $86$; in \cite[Theorem~E]{HS4} we showed
\[
\NS(X)/L\;\cong\;(\Z/3)^{18}.
\]
So these curves do not generate $\NS(X)$ over $\Z$. The present paper fills the gap with explicit curves.

\begin{theorem}[The Half-Conic Theorem]\label{thm:main}
$\NS(X)$ is generated over $\Z$ by the classes of the $108$ lines, the $144$ Aoki--Shioda curves \eqref{eq:AS}, and the $18$ smooth curves of genus $1$ and degree $4$
\[
E^{(ij|kl)}_r=\big\{\,x_k^2=Q^{(r)}_1(x_i,x_j),\ \ x_l^2=Q^{(r)}_2(x_i,x_j)\,\big\}\subset X,\qquad r=1,2,3,
\]
where $\{i<j\}$ runs over the six $2$-element subsets of $\{0,1,2,3\}$, $\{k<l\}$ is its complement, and $(Q^{(r)}_1,Q^{(r)}_2)$ are the three pairs of binary quadratic forms of Table~\ref{tab:Q}, which satisfy $Q_1^3+Q_2^3=-(u^6+v^6)$.
\end{theorem}

The proof has three ingredients: the curves lie on $X$; their intersection numbers, computed exactly; and the discriminant of \cite{ABB}. With them, the lattice $M$ spanned by the $270$ curves satisfies $L\subseteq M\subseteq\NS(X)$, $M/L\cong(\Z/3)^{18}$ and $|\det M|=2^{40}3^{30}=|\disc\NS(X)|$, so $M=\NS(X)$ (\S\ref{sec:proof}). The lattice part of this argument is checked in Lean~4 with Mathlib (\S\ref{sec:lean}).

\paragraph{The name.} Squaring the coordinates maps $X$ onto the Fermat cubic surface $S=\{y_0^3+y_1^3+y_2^3+y_3^3=0\}$, with degree $8$. Each quartic $E$ maps onto a conic $C$ of $S$, and the pull-back of $C$ is $E+\sigma E$ for a sign change $\sigma$; the sum $E+\sigma E$ lies in $L$, and the class of $E$ modulo $L$ is the anti-invariant \emph{half} $\tfrac12(E-\sigma E)$ (Proposition~\ref{prop:conic}). So the missing classes of $\NS(X)$ are halves of pull-backs of conics of the Fermat cubic.

\paragraph{How the curves were found.} The six summands $(\Z/3)^3$ of $\NS(X)/L$ correspond to the six ordered partitions $(\{i,j\},\{k,l\})$ of $\{0,1,2,3\}$ into two pairs (\S\ref{sec:L}). Dividing $X$ by the group $G\cong(\Z/2)^2$ of sign changes of $x_k$ and $x_l$ gives a K3 surface $Y$ with an elliptic fibration of $j$-invariant $0$, whose N\'eron--Severi lattice has discriminant $-108$ by Shioda \cite[Example~8.1]{Sh08}. The curves of $X$ already known give on $Y$ a sublattice of index $27$, and the missing index is supplied by $54$ sections of degree at most $2$ that do not come from lines (\S\ref{sec:K3}). Pulled back to $X$ these sections are our quartics. Finding sections of such K3 surfaces through the geometry of a cubic surface goes back to Shioda \cite[\S4]{Sh00} and Kumar--Kuwata \cite[\S7.4]{KK}; they work with $E_1\not\cong E_2$, and here $E_1\cong E_2$ has $j=0$.

\paragraph{Degree 10 (new in version 2).} Let $X_{10}$ be the Fermat surface of degree $10$, and $L_{10}$ the lattice spanned by its $300$ lines and $480$ Aoki--Shioda curves of types (i) and (iii-b) of \cite[Theorem~1.2]{AS10}. Then $L_{10}$ has rank $362=\rho(X_{10})$ and index $5^{90}$ in $\NS(X_{10})$ (Propositions 10 and 11).

\medskip\noindent\textbf{Theorem 14} (proved in \S\ref{sec:proof10}). \itshape $\NS(X_{10})$ is generated over $\mathbb{Z}$ by the classes of the $300$ lines, the $480$ Aoki--Shioda curves of types (i) and (iii-b) (\S\ref{sec:L10}) and the $1500$ images, under the group $\mathfrak S_4\ltimes\mu_{10}^4/\mu_{10}$, of the curve
\[
W=\big\{\,x_0^2+x_1^2=\lambda\,(x_2^2+x_3^2),\ \ x_1^4-\lambda x_1^2(x_2^2+x_3^2)+i\lambda\,x_0x_1(x_2^2-x_3^2)+\lambda^2(x_2^4+x_3^4)=0\,\big\},\qquad \lambda=2^{-2/5}
\]
\upshape

(Another root of $\lambda^5=\tfrac14$ gives an image of $W$.) $W$ is half of the pull-back of a plane quartic of the Fermat quintic surface, and its construction is the degree-$10$ form of the half-conic recipe (\S\ref{sec:deg10}). The proof follows the same pattern as for Theorem 1, with one difference: the discriminant of $\NS(X_{10})$ is our own computation (\S\ref{sec:disc10}).

\paragraph{Degrees 8 and 14 (new in version 3).} Since $\gcd(8,6)=\gcd(14,6)=2$, the lines do not span $\NS\otimes\Q$ for these degrees either \cite{Sh82,SSvL}. Write $e_1,\dots,e_4$ for the elementary symmetric polynomials and $p_k=\sum_i x_i^k$ for the power sums of $x_0,\dots,x_3$.

\medskip\noindent\textbf{Theorem 18} (proved in \S\ref{sec:proof8}). \itshape Let $t$ be a root of $f(t)=t^4-4t^3+8t^2-8t+2$, let $\delta$ satisfy $\delta^2=t^3-3t^2+4t-1$, and put $Q_t=p_2+t\,e_2$ and
\[
R=t(t-1)(t-2)\,e_2^2+\big(t^2-1+\delta\big)\,e_1e_3+\big(1+t-t^2+\delta\,(t^3-3t^2+5t-5)\big)\,e_4 .
\]
Then $\NS(X_8)$ is generated over $\Z$ by the classes of the $192$ lines and of the $512$ images, under the diagonal group $\mu_8^4/\mu_8$, of the curve
\[
C=\{\,Q_t=0,\ \ R=0\,\}\subset X_8 ,
\]
a smooth complete intersection of type $(2,4)$, of degree $8$ and genus $9$ \textup{(}Proposition~\ref{prop:C8}\textup{)}. This holds for each of the four roots $t$ and both signs of $\delta$.\upshape

\medskip\noindent\textbf{Theorem 25} (proved in \S\ref{sec:proof14}). \itshape Let $G=\mathfrak S_4\ltimes\mu_{14}^4/\mu_{14}$. $\NS(X_{14})$ is generated over $\Z$ by the classes of the $588$ lines, the $672$ Aoki--Shioda curves of types \textup{(i)} and \textup{(iii-b)} \textup{(\S\ref{sec:L14})}, the images under $G$ of
\[
W_{14}=\{\,p_2=0,\ \ p_4=2e_4\,\}=\Big\{\textstyle\sum_i x_i^2=0,\ \ \sum_i x_i^4=2x_0x_1x_2x_3\Big\},
\]
and the images under $G$ of the curve $D=X_{14}\cap\{S_4=0\}\cap\{S_6=0\}$ of Proposition~\ref{prop:D14}, a complete intersection of a quartic and a sextic, of degree $24$ and arithmetic genus $73$, defined over $\Q(\zeta_{28},2^{1/7})$.\upshape

\medskip
At degree $8$ the proof is again a determinant identity: the $704$ curves span a lattice of rank $176=\rho(X_8)$ with $|\det|=2^{300}=|\disc\NS(X_8)|$, the discriminant being computed by the method of \S\ref{sec:disc10} (\S\ref{sec:deg8}). At degree $14$ the proof has three steps (\S\ref{sec:deg14}): the lattice $L_{14}$ of the lines and Aoki--Shioda curves satisfies $\NS(X_{14})/L_{14}\cong\Z^{48}\oplus(\Z/7)^{144}$; the images of $W_{14}$ fill the free part and saturate, at every prime, every block of $\NS(X_{14})$ that contains one of its $48$ characters; and the images of $D$ generate the remaining quotient, a module of dimension $144$ over $\F_7[G]$ whose top has dimension $6$. Like $W$ at degree $10$, the new curves are halves: $X_8\cap\{Q_t=0\}=C+C'$; $W_{14}$ is half of the pull-back of a plane quartic of the Fermat septic surface (in the spirit of Aoki's cycles \cite{Aok87}); and the quartic section $X_{14}\cap\{S_4=0\}$ is $D+\sigma_0D$ plus eight lines. For degrees $8$ and $14$ the finite algebra is certified in Lean~4 (\S\ref{sec:ver8}, \S\ref{sec:ver14}): at degree $8$ the determinant and the index lemma; at degree $14$ that the $42$ curves give $42$ distinct classes, that each has a non-zero invariant modulo $7$, and that the translates of any one of them span the whole $7$-part of the quotient. The intersection numbers, the Picard numbers and the discriminants enter Lean as cited data.

\paragraph{Plan.} \S\ref{sec:L} recalls the curves and the lattice $L$. \S\ref{sec:K3} studies the K3 surfaces under pairs and classifies their sections of degree at most $2$. \S\ref{sec:quartics} defines the quartics and proves their geometric properties. \S\ref{sec:proof} proves Theorem~\ref{thm:main}. \S\ref{sec:lean} describes the Lean certificate. \S\ref{sec:deg10}, new in version 2, treats the surface of degree $10$. \S\ref{sec:deg8} and \S\ref{sec:deg14}, new in version 3, treat the surfaces of degrees $8$ and $14$. \S\ref{sec:history} says what was known before; then come the sections \emph{How it was made} and \emph{For automated readers}, and the appendices give the data.

\section{The lines, the Aoki--Shioda curves and the lattice \texorpdfstring{$L$}{L}}\label{sec:L}

\paragraph{The curves.} Let $\zeta=e^{2\pi i/12}$. The $108$ lines of $X$ are
\[
\{x_a=\eta\,x_b,\ x_c=\eta'\,x_d\},\qquad \eta^6=\eta'^6=-1,\quad \{a,b\}\sqcup\{c,d\}=\{0,1,2,3\}.
\]
Let $c\in\C$ with $c^3=-2$. The Aoki--Shioda curves we use are the images of
\begin{equation}\label{eq:AS}
\{\,x_a^2=c\,x_bx_c,\ \ x_b^3-x_c^3=\pm i\,x_d^3\,\}
\end{equation}
under the group $\mathfrak S_4\ltimes\mu_6^4/\mu_6$ of permutations and diagonal scalings of the coordinates; there are $144$ of them. They lie on $X$ because $x_a^6=c^3x_b^3x_c^3=-2x_b^3x_c^3$ and $x_b^6+x_c^6-2x_b^3x_c^3=(x_b^3-x_c^3)^2=-x_d^6$. Each is a smooth complete intersection of type $(2,3)$, of degree $6$ and genus $4$; since $K_X=2h$, adjunction gives $C^2=-6$, and a line $\ell$ has $\ell^2=-4$. These are the curves of type~(i) of \cite[Theorem~1.2]{AS10}; curves of the other types of that list also exist for $m=6$ and are not used here, and we do not compare the full list of \cite{AS83} with ours.

\paragraph{Intersection numbers.} For distinct curves $C,D$ on $X$ we have $C\cdot D=\operatorname{length}\mathcal O_{\Pp^3}/(I_C+I_D)$, the curves being reduced with saturated ideals and meeting properly. The $252\times252$ Gram matrix of the lines and Aoki--Shioda curves was computed in two independent ways: (a) by these lengths over the finite fields $\F_{109}$ and $\F_{157}$, where all the curves are defined; (b) exactly over $\Q(\zeta,c)$: lines against lines by a $4\times4$ determinant, lines against Aoki--Shioda curves as the degree of the gcd of the two restricted binary forms, and Aoki--Shioda curves against each other by Gr\"obner bases (Singular) on one representative of each of the $18$ orbits of unordered pairs under the symmetry group. The two matrices agree in all $63\,504$ entries.

\begin{proposition}\label{prop:L}
The lattice $L$ spanned by the $108$ lines and the $144$ Aoki--Shioda curves has rank $86$, elementary divisors $1^{37}\,3^{29}\,12^{4}\,36^{15}\,108$, and $\det L=-2^{40}3^{66}$. The lines alone span a lattice of rank $62$ with elementary divisors $1^{37}\,3^{13}\,12^{8}\,36^{3}\,108$ and determinant $-2^{24}3^{30}$.
\end{proposition}

The signs are those forced by the signature $(1,r-1)$ of a lattice of rank $r$ that contains the class of a plane section; \cite[Table~1]{AMV} prints the opposite sign for the row $(2,6)$.\footnote{This was already noted in \cite[\S1, footnote]{WM9}.} By \cite[Remark~3.5]{ABB}, $[\NS(X):L]^2=2^{40}3^{66}/2^{40}3^{30}$, so $[\NS(X):L]=3^{18}$. In \cite[Theorem~E]{HS4} we showed that $\NS(X)/L\cong(\Z/3)^{18}$. Under the action of the diagonal group $\mu_6^4/\mu_6$ the $3$-part of the discriminant group of $L$ splits by characters, and $\NS(X)/L$ is the sum of six copies of $(\Z/3)^3$, one for each $2$-element subset $\{i,j\}$: the part on which the sign changes of $x_i,x_j$ act by $-1$ and those of $x_k,x_l$ act trivially; we do not use this splitting in the proof, but it is how the K3 surfaces of \S\ref{sec:K3} enter.

\section{The K3 surface under a pair}\label{sec:K3}

Fix an ordered partition $(\{i,j\},\{k,l\})$ of $\{0,1,2,3\}$ and let $G\cong(\Z/2)^2$ be generated by $x_k\mapsto-x_k$ and $x_l\mapsto-x_l$. With $p=x_k^2$, $q=x_l^2$,
\[
Y=X/G=\{\,x_i^6+x_j^6+p^3+q^3=0\,\}\subset\Pp(1,1,2,2).
\]
$Y$ is a K3 surface with three singular points of type $A_1$, at $x_i=x_j=0$, $p^3+q^3=0$; let $\tilde Y$ be its minimal resolution, and $\pi\colon X\dashrightarrow\tilde Y$ the quotient map. Since $\pi^*\pi_*c=\sum_{g\in G}g^*c$, on $G$-invariant classes $\pi^*\pi_*$ is multiplication by $4$; so the part of $\NS(X)/L$ on which $G$ acts trivially is spanned, at the prime $3$, by pull-backs of curves of $\tilde Y$.

\paragraph{The fibration.} The pencil $t=x_j/x_i$ makes $\tilde Y$ an elliptic surface over $\Pp^1$ whose fibre over $t$ is the plane cubic $p^3+q^3+f(t)\,s^3=0$, $f=1+t^6$, with $j=0$; over $\C$ its Weierstrass form is $y^2=x^3+f(t)^2$. It has six singular fibres of type $\mathrm{IV}$, at the roots of $f$, trivial lattice $U\oplus A_2^6$, Mordell--Weil torsion $\Z/3$, Mordell--Weil rank $6$, and $\rho(\tilde Y)=20$; after $t\mapsto\zeta' t$ with $\zeta'^6=-1$ and $(x,y)\mapsto(x/t^2,y/t^3)$, $\tilde Y$ is Shioda's surface $F^{(6)}_{0,1}\colon y^2=x^3+t^6+t^{-6}-2$, and Shioda \cite[Example~8.1]{Sh08} gives $|\disc\NS(\tilde Y)|=108$.

\begin{proposition}\label{prop:known}
The images on $\tilde Y$ of the $252$ lines and Aoki--Shioda curves of $X$, together with the three exceptional curves, span a sublattice of $\NS(\tilde Y)$ of rank $20$ and discriminant $-2^2\cdot3^9$, hence of index $27$. The same holds for each of the six ordered partitions.
\end{proposition}

\paragraph{Sections of degree at most two.} A section of the fibration given by binary forms of degree at most $2$ is a pair $(Q_1,Q_2)$ of binary quadratic forms with
\begin{equation}\label{eq:Q}
Q_1(u,v)^3+Q_2(u,v)^3=-(u^6+v^6).
\end{equation}
Let $\omega=e^{2\pi i/3}$, and let $r_0,\dots,r_5$ be the six roots of $r^6=-1$, so that $u^6+v^6=\prod_\nu(u-r_\nu v)$. A \emph{pairing} is a partition of $\{r_0,\dots,r_5\}$ into three pairs; to a pairing we attach the three monic quadratics $q_m=(u-r v)(u-r'v)$, one for each pair $\{r,r'\}$.

\begin{lemma}\label{lem:pairings}
The solutions of \eqref{eq:Q} are exactly the following. Take a pairing whose quadratics $q_0,q_1,q_2$ are linearly dependent, $c_0q_0+c_1q_1+c_2q_2=0$ with $(c_0,c_1,c_2)\neq0$ (then all $c_m\neq0$); take $\lambda$ with $\lambda^3c_0c_1c_2=-1$; put $a_m=\lambda c_m\omega^{-m}$ and
\[
Q_1=\tfrac13\,(a_0q_0+a_1q_1+a_2q_2),\qquad Q_2=\tfrac13\,(a_0q_0+\omega^{-1}a_1q_1+\omega^{-2}a_2q_2).
\]
Of the $15$ pairings exactly $4$ are dependent: the antipodal pairing $\{r,-r\}$ and three others. Each dependent pairing gives $18$ solutions ($3$ choices of $\lambda$ and $3!$ orders of the pairs), so \eqref{eq:Q} has $72$ solutions.
\end{lemma}

\begin{proof}
Put $S_m=Q_1+\omega^mQ_2$, so that $S_0S_1S_2=Q_1^3+Q_2^3=-(u^6+v^6)$. Each $S_m$ has degree at most $2$ and the product has degree $6$ with six distinct roots, so $S_m=a_mq_m$ for a pairing and constants $a_m$. Since $\sum_m\omega^mS_m=(1+\omega+\omega^2)Q_1+(1+\omega^2+\omega^4)Q_2=0$, the $q_m$ are dependent, with $\omega^ma_m=\lambda c_m$ for some $\lambda$ (the relation among three dependent quadratics, no two proportional, is unique up to a scalar). Then $S_0S_1S_2=\lambda^3c_0c_1c_2\,q_0q_1q_2$ forces $\lambda^3c_0c_1c_2=-1$, and $Q_1=\frac13\sum S_m$, $Q_2=\frac13\sum\omega^{-m}S_m$. Conversely these formulas give $S_m=a_mq_m$ and \eqref{eq:Q}. The count of dependent pairings is a finite check on the $15$ pairings.
\end{proof}

The $18$ sections from the antipodal pairing are the images of lines. The other $54$ are new.

\begin{proposition}\label{prop:K3full}
For each ordered partition, the sublattice of Proposition~\ref{prop:known} together with the $54$ new sections spans $\NS(\tilde Y)$: the span has rank $20$ and discriminant $-2^2\cdot3^3=-108$. One section from each of the $18$ new classes suffices. The new sections are defined over $\Q(\zeta,\sqrt[3]2)$ and none of them over $\Q(\zeta)$ alone.
\end{proposition}

The discriminant of the span is $-108$ times the square of its index in $\NS(\tilde Y)$; computing it from the heights of the sections gives exactly $-108$, Shioda's value, so the index is $1$. Propositions~\ref{prop:known} and~\ref{prop:K3full} are computations (heights of sections and intersection numbers on $\tilde Y$); they explain where the quartics come from and are not used in the proof of Theorem~\ref{thm:main}.

\section{The quartics}\label{sec:quartics}

Pulling back a section $(Q_1,Q_2)$ along $X\to Y$ gives
\[
E=\{\,x_k^2=Q_1(x_i,x_j),\ \ x_l^2=Q_2(x_i,x_j)\,\}\subset\Pp^3,
\]
a complete intersection of two quadrics. It lies on $X$ because $x_k^6+x_l^6=Q_1^3+Q_2^3=-(x_i^6+x_j^6)$ by \eqref{eq:Q}.

\begin{proposition}\label{prop:smooth}
If $Q_1Q_2$ has four distinct roots, then $E$ is a smooth connected curve of genus $1$ with $E\cdot h=4$ and $E^2=-8$. This holds for the three pairs of Table~\ref{tab:Q}, hence for the $18$ quartics of Theorem~\ref{thm:main}.
\end{proposition}

\begin{proof}
The projection $(x_i:x_j)$ makes $E$ a $(\Z/2)^2$-cover of $\Pp^1$, the two sign changes acting on $x_k$ and $x_l$; it is branched over the two roots of $Q_1$ (where $x_k=0$) and the two roots of $Q_2$ (where $x_l=0$). At a root of $Q_1$, $x_l\neq0$ and the differential of $Q_1$ is nonzero, so the Jacobian matrix of the two equations has rank $2$; similarly at the roots of $Q_2$, and elsewhere $x_kx_l\neq0$. So $E$ is smooth. Neither $Q_1$, $Q_2$ nor $Q_1Q_2$ is a square, so $E$ is connected, and Riemann--Hurwitz gives $2g-2=4(-2)+4\cdot2=0$. A complete intersection of two quadrics has degree $4$, and adjunction on $X$ ($K_X=2h$) gives $E^2=2g-2-2E\cdot h=-8$. For the three pairs of Table~\ref{tab:Q} the discriminants of $Q_1$ and $Q_2$ and their resultant are nonzero.
\end{proof}

\begin{proposition}\label{prop:conic}
Let $\varphi\colon X\to S=\{y_0^3+y_1^3+y_2^3+y_3^3=0\}$, $y=x^2$, and let $\sigma$ be the sign change of $x_j$. Then $C=\varphi(E)$ is a conic of $S$, tangent to the planes $y_i=0$ and $y_j=0$; the plane of $C$ cuts $S$ in $C$ and a line $R=\{y_i+\beta y_j=0,\ y_k+\gamma y_l=0\}$, $\beta^3=\gamma^3=1$; and
\[
\varphi^*C=E+\sigma E,\qquad E+\sigma E+\ell_1+\ell_2+\ell_3+\ell_4\sim2h,
\]
where $\ell_1,\dots,\ell_4$ are the four lines of $X$ over $R$.
\end{proposition}

\begin{proof}
On $E$, $(y_i,y_j,y_k,y_l)=(u^2,v^2,Q_1(u,v),Q_2(u,v))$ with $(u:v)=(x_i:x_j)$. These are four quadratic forms in the $3$-dimensional space spanned by $u^2,uv,v^2$, so they satisfy a linear relation, the plane $\Pi$ of $C$; and $(u:v)\mapsto(u^2:v^2:Q_1:Q_2)$ parametrizes a conic, since $Q_1$ or $Q_2$ has a nonzero $uv$ coefficient. The restriction of $y_i=u^2$ vanishes doubly at $u=0$, so $C$ is tangent to $y_i=0$; likewise for $y_j$. The map $E\to C$ has degree $4$ (the signs of $x_k,x_l$), and $\varphi$ has degree $8$, so $\varphi^*C$ has two components of degree $4$: $E$ and $\sigma E$, the second given by $(Q_1(u,-v),Q_2(u,-v))$. For the three pairs of Table~\ref{tab:Q} the equation of $\Pi$ has the form $a(y_i+\beta y_j)+a'(y_k+\gamma y_l)=0$ with $\beta^3=\gamma^3=1$ (a direct computation), so $\Pi$ contains the line $R$, which lies on $S$; it is the residual line of $\Pi\cap S$. Its pull-back $\{x_i^2+\beta x_j^2=0,\ x_k^2+\gamma x_l^2=0\}$ is four lines of $X$, and $\varphi^*\Pi$ is a quadric section of $X$, linearly equivalent to $2h$.
\end{proof}

Since the lines, and hence $h$ (the plane $x_a=\eta x_b$ cuts $X$ in six lines), lie in $L$, the proposition gives $E+\sigma E\in L$, so $2[E]\equiv[E]-[\sigma E]\pmod L$; at the prime $3$, the class of $E$ modulo $L$ is the anti-invariant half $\tfrac12([E]-[\sigma E])$.

\begin{proposition}\label{prop:binomial}
Let $E=\{x_k^2=Q_1(x_i,x_j),\ x_l^2=Q_2(x_i,x_j)\}$, where $Q_1,Q_2$ have nonzero discriminants, no common root, and do not vanish at $(1:0)$ or $(0:1)$. Then $E$ lies on no binomial surface $\{m_1=\kappa\,m_2\}$, $m_1\neq m_2$ monomials of the same degree, $\kappa\neq0$. In particular $E$ is not an Aoki--Shioda curve.
\end{proposition}

\begin{proof}
On the chart $x_i=1$ the function field of $E$ is $\C(t)(\sqrt{Q_1(1,t)},\sqrt{Q_2(1,t)})$, $t=x_j$. A binomial relation becomes $t^{e_1}\,Q_1^{e_2/2}\,Q_2^{e_3/2}=\kappa$ with integers $e_\nu$. At a point of $E$ over a root of $Q_1$ (which is not $0$, not $\infty$ and not a root of $Q_2$) only $\sqrt{Q_1}$ has nonzero order, so $e_2=0$; likewise $e_3=0$, and then $t^{e_1}=\kappa$ forces $e_1=0$; by homogeneity $m_1=m_2$. Every Aoki--Shioda curve of \cite{AS83} lies on a binomial surface: in the list restated in \cite[Theorem~1.2]{AS10} the equation $f_2$ is always a binomial (in \eqref{eq:AS} it is written first).
\end{proof}

The hypotheses hold for the three pairs of Table~\ref{tab:Q} (their extreme coefficients $A,C$ are nonzero, and see Proposition~\ref{prop:smooth}), and for all $54$ new sections of each ordered partition.

\section{Proof of the Half-Conic Theorem}\label{sec:proof}

\paragraph{The classes of the quartics.} Choose $86$ of the $252$ lines and Aoki--Shioda curves whose Gram matrix $G_B$ has $\det G_B=-2^{40}3^{66}=\det L$ (the deposited choice does); then these $86$ classes form a basis $B$ of $L$, and every other line and Aoki--Shioda class is an integral combination of $B$. The class of a curve $D$ in $L\otimes\Q$ is $G_B^{-1}w_D$, where $w_D$ is the vector of intersection numbers $D\cdot b$, $b\in B$. For the quartics, these numbers were computed as lengths of the schemes $E\cap D$ over $\F_{109}$ for the partition $(\{0,1\},\{2,3\})$, the other five following by the exact action of $\mathfrak S_4$ on the equations; an independent reader recomputed them by lengths for all $324$ quartics.

\begin{theorem}\label{thm:M}
Let $M$ be the lattice spanned by $L$ and the $18$ quartics of Theorem~\ref{thm:main}. Then each quartic has coordinates with denominator exactly $3$ in the basis $B$; the $18$ quartics are linearly independent modulo $L$ over $\F_3$; $M/L\cong(\Z/3)^{18}$; and $|\det M|=2^{40}3^{30}$. Moreover each of the $324$ quartics coming from the $54$ new sections of the six ordered partitions lies in $M$.
\end{theorem}

\begin{proof}
The first two statements are computations on the integer vectors $3G_B^{-1}w_E$. They give $M/L\cong(\Z/3)^{18}$, and $|\det M|=|\det L|/[M:L]^2=2^{40}3^{66}/3^{36}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
$M$ is spanned by classes of curves on $X$, so $M\subseteq\NS(X)$, and both have rank $86$. Hence $[\NS(X):M]^2=|\det M|/|\disc\NS(X)|=2^{40}3^{30}/2^{40}3^{30}=1$, by \cite[Remark~3.5]{ABB} and Theorem~\ref{thm:M}.
\end{proof}

\paragraph{Characteristic zero.} The curves are defined over $K=\Q(\zeta,\sqrt[3]2)$ with coefficients integral at a prime $\mathfrak p\mid109$ of $K$; $109$ splits completely in $K$ ($z\mapsto8$, $\kappa\mapsto57$). $X$ has good reduction at $\mathfrak p$, and each curve reduces to a curve of the same type and degree. Intersection numbers of divisors in a smooth proper family are constant \cite[Ch.~20]{Ful}, so the lengths over $\F_{109}$ are the intersection numbers over $\C$. The Gram matrix of the $252$ lines and Aoki--Shioda curves was also computed exactly over $K$ (\S\ref{sec:L}).

\section{Verification in Lean}\label{sec:lean}

The lattice part of the proof is checked in Lean~4 \cite{Lean} with Mathlib \cite{Mathlib}, in a project deposited with this paper (library \texttt{LatCert}, data and theorems \texttt{SexticNS}). The geometric input enters as integer data: the Gram matrix $G$ of the $86$ basis curves, the matrix of coordinates of the other $166$ line and Aoki--Shioda classes, and the matrix $Y$ of the coordinates of the $324$ quartics multiplied by $3$. That these numbers are the intersection numbers of the curves on $X$ (\S\ref{sec:L}, \S\ref{sec:proof}), that $\rho(X)=86$, and that $|\disc\NS(X)|=2^{40}3^{30}$ \cite{ABB} are not formalized; they enter as data and as the hypothesis of P6. The kernel proves:
\begin{itemize}
\item[P1] $|\det G|=2^{40}3^{66}$, through integer matrices $V,W,H$ with $WV=1$ and $VG=H$ upper triangular;
\item[P2] the $166$ other classes have integer coordinates in the basis;
\item[P3] each of the $324$ quartics has coordinates in $\frac13\Z^{86}$, and none in $\Z^{86}$;
\item[P4] an $18\times18$ minor of the coordinates of the $18$ chosen quartics, multiplied by $3$, is prime to $3$, so they are independent modulo $L$ over $\F_3$;
\item[P5] the lattice $M$ has an explicit basis $Q$, upper triangular, with $|\det(QGQ^{T})|=2^{40}3^{30}$; one theorem (\texttt{M\_span}) states that the rows of $Q$ span exactly $L$ and the $18$ chosen quartics, and another (\texttt{P5c}) that every one of the $324$ quartics lies in $M$;
\item[P6] for every lattice $N\supseteq M$ with $|\disc N|=2^{40}3^{30}$, $N=M$.
\end{itemize}
P6 applied to $N=\NS(X)$ is Theorem~\ref{thm:main}. All products and determinants are checked by the kernel row by row (\texttt{decide}); there is no \texttt{sorry} and no \texttt{native\_decide}, and \texttt{\#print axioms} of every final theorem shows only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. As controls, the same code proves $|\det|=1$ for a basis of $\NS$ of the Fermat cubic surface spanned by $7$ of its $27$ lines, and rejects eight files in which one entry of $G$, $H$, $V$, $W$, of the coordinates of the $166$ classes or of the quartics, or of the matrix of \texttt{P5c} is changed, or one quartic is removed. The project has $130$ Lean files ($11\,778$ lines, $1\,964$ theorems, $2\,933$ definitions) and builds from scratch in about $23$ minutes with a peak memory below $2.5$~GB. A row-by-row certificate is used because a single \texttt{decide} on an $86\times86$ product exceeds the memory of a desktop machine; the options are \texttt{maxHeartbeats 0} on the data definitions only and \texttt{maxRecDepth}. The project, its build script, the list of the control files and all the data are in the deposit (\texttt{fermat-sextic-ns-lean}).

\section{Degree 10}\label{sec:deg10}

Let $X'=X_{10}=\{x_0^{10}+x_1^{10}+x_2^{10}+x_3^{10}=0\}$, so $K_{X'}=6h$, $b_2(X')=658$ and $\rho(X')=362$ \cite{Sh82}. Since $\gcd(10,6)=2$, the lines do not span $\NS(X')\otimes\mathbb{Q}$ \cite{SSvL,Sh82}.

\subsection{The lattice $L_{10}$}\label{sec:L10}

\textbf{The curves.} The $300$ lines of $X'$ are $\{x_a=\eta x_b,\ x_c=\eta' x_d\}$ with $\eta^{10}=\eta'^{10}=-1$. The Aoki--Shioda curves of type (i) are the images of
\[
\{\,x_a^2=c\,x_bx_c,\ \ x_b^5-x_c^5=\pm i\,x_d^5\,\},\qquad c^5=-2,
\]
under $\mathfrak S_4\ltimes\mu_{10}^4/\mu_{10}$: $240$ curves, smooth complete intersections of type $(2,5)$, of degree $10$, genus $16$ and self-intersection $-30$. They lie on $X'$ for the same reason as in \S\ref{sec:L}: $x_a^{10}=-2x_b^5x_c^5$ and $x_b^{10}+x_c^{10}-2x_b^5x_c^5=(x_b^5-x_c^5)^2=-x_d^{10}$. The curves of type (iii-b) of \cite[Theorem~1.2]{AS10} are the images of the curve given by the saturation, with respect to $(x_2,x_3)$, of the ideal of
\[
x_2\,(x_0^5+x_1^5+i\,x_2^5)-\sqrt2\,(-8)^{-1/10}\,x_0^2x_1^2x_3^2,\qquad x_3^4-(-8)^{1/5}\,x_0x_1x_2^2,
\]
for the choices of the roots ($i$, $\sqrt2$, $(-8)^{1/10}$ and $(-8)^{1/5}$: $2\cdot2\cdot10\cdot5=200$ choices) for which this curve lies on $X'$: $20$ of them pass, the others give only points, and the passing ones lie in one orbit of $240$ curves, of degree $20$, arithmetic genus $41$ and self-intersection $-40$. The deposited data give every one of the $780$ curves by its equations over finite fields $\mathbb{F}_\ell$ with $\ell\equiv1\pmod{40}$ in which all the roots exist ($\ell=241, 641$ in the deposit).

\begin{proposition}
The lattice $L_{10}$ spanned by the $300$ lines and the $480$ Aoki--Shioda curves has rank $362$, signature $(1,361)$ and $\det L_{10}=-2^{320}5^{402}$; its non-trivial elementary divisors are $5^{18}\,10^{145}\,50^{79}\,100^{24}\,200^{15}\,1000$. The lines and the curves of type (i) alone span a lattice of rank $314$, and the lines and the curves of type (iii-b) alone one of rank $266$, so both types are needed.
\end{proposition}

The intersection numbers were computed as lengths of $\mathcal O_{\mathbb P^3}/(I_C+I_D)$ over $\mathbb{F}_{241}$ and $\mathbb{F}_{641}$ in one computation, and over $\mathbb{F}_{12721}$ and $\mathbb{F}_{13121}$ in an independent one with its own lists of curves; all four give the same lattice. They are the intersection numbers over $\mathbb C$ by the specialization argument of \S\ref{sec:proof}: $X'$ is smooth over $\mathbb Z[1/10]$, every curve is defined over a number field in which $\ell$ has a prime of degree $1$, and the curves reduce flatly, with the same degree and arithmetic genus.

\subsection{The discriminant of $\NS(X_{10})$}\label{sec:disc10}

\begin{proposition}
$|\disc\NS(X')|=2^{320}5^{222}$, and the discriminant group is
\[
(\mathbb Z/2)^{78}\oplus(\mathbb Z/10)^{146}\oplus(\mathbb Z/20)^{5}\oplus(\mathbb Z/100)^{19}\oplus(\mathbb Z/200)^{15}\oplus\mathbb Z/1000 .
\]
Hence $[\NS(X'):L_{10}]=5^{90}$.
\end{proposition}

This is the one input of Theorem 14 that we did not find in the literature, so we say how it was obtained. The affine part $U=X'\cap\{x_3\neq0\}$ has $H_2(U,\mathbb Z)=\Lambda e$ with $\Lambda=\mathbb Z[t_1,t_2,t_3]/(1+t_i+\dots+t_i^{9})_{i=1,2,3}$, of rank $9^3=729$; its intersection form was computed by Pham \cite{Pham}, and in modern terms it is the symmetrization $L+L^{T}$ of the tensor (Sebastiani--Thom) product $L$ of the Seifert forms of $x^{10}$, normalized so that $e\cdot e=-2$. The image of $H_2(U)$ in $H^2(X')$ is $h^{\perp}$, the radical being spanned by the characters with $a_1+a_2+a_3\equiv0$. The transcendental lattice $T=\NS(X')^{\perp}$ is the sublattice of the functions in $\Lambda$ that vanish on every Hodge character, modulo the radical, the Hodge characters being given by Shioda's criterion \cite{Sh79}; since $H^2(X',\mathbb Z)$ is unimodular, $\disc\NS(X')$ and $\disc T$ have the same absolute value and isomorphic groups. Two programs, written independently, carry out this computation: the first evaluates the discriminant group prime by prime as a quotient of the group ring of the diagonal group (the engine deposited with \cite{HS4}), the second builds Pham's form and the lattice $T$ directly. Both give the group above, and both programs, with their outputs, are in the deposit (\texttt{disc-ns-x10}). The same programs give $|\disc\NS(X_4)|=64$ and $|\disc\NS(X_6)|=2^{40}3^{30}$, which agrees with \cite{ABB}. The method is the one we used for \cite[Theorem~E]{HS4}.

\subsection{The curve $W$}

On the Fermat quintic surface $X_5=\{y_0^5+y_1^5+y_2^5+y_3^5=0\}$ take the line $\ell=\{y_0+y_1=0=y_2+y_3\}$ and the planes $y_0+y_1=\lambda\,(y_2+y_3)$ through it. With $Q_4(a,b)=(a^5+b^5)/(a+b)$, the residual of $\ell$ in such a plane is the quartic
\[
C_\lambda=\{\,y_0+y_1=\lambda(y_2+y_3),\ \ \lambda\,Q_4(y_0,y_1)+Q_4(y_2,y_3)=0\,\}.
\]
On $C_\lambda$ the coordinate plane $\{y_0=0\}$ cuts the binary quartic $\lambda^5(y_2+y_3)^4+Q_4(y_2,y_3)$, and writing $Q_4=p^4-5p^2q+5q^2$ with $p=a+b$, $q=ab$ shows that it is a square exactly when $\lambda^5=\tfrac14$; then it equals $\tfrac54(y_2^2+y_3^2)^2$, and $\{y_0=0\}$ and, by symmetry, $\{y_1=0\}$ are bitangent to $C_\lambda$. Fix such a $\lambda$, real.

\begin{proposition}
(a) $C=C_\lambda$ is defined over $\mathbb Q(\sqrt[5]2)$, is irreducible, and has exactly two ordinary nodes, so its normalization has genus $1$. (b) Under $\varphi:X'\to X_5$, $y_i=x_i^2$, the pull-back $\varphi^{-1}(C)$, of degree $16$, is the union of $W$ (Theorem 14) and its image under $x_0\mapsto-x_0$. (c) $W$ is a smooth complete intersection of type $(2,4)$, defined over $\mathbb Q(\sqrt[5]2,i)$, of degree $8$ and genus $9$, with $W^2=-32$. Its stabilizer in $\mathfrak S_4\ltimes\mu_{10}^4/\mu_{10}$, a group of order $24\,000$, has order $16$, so $W$ has $1500$ images.
\end{proposition}

\begin{proof}
That $W\subset X'$ and $W\subset\varphi^{-1}(C)$ is checked exactly over $\mathbb Q(\sqrt[5]2,i)$: the equation of $X'$ and the pulled-back equation of $C$ lie in the ideal of $W$. The nodes of $C$, the smoothness of $W$, the splitting of $\varphi^{-1}(C)$ into two components of degree $8$, and the stabilizer were computed over $\mathbb F_{12721}$ and $\mathbb F_{13121}$, where all the roots exist, and over $\mathbb F_{241}$ and $\mathbb F_{641}$ in the other computation. They were also checked exactly over $\mathbb Q(\sqrt[5]2,i)$: the singular scheme of $C$ is reduced of length $2$ and $C$ is irreducible; $\operatorname{Sing}W=\emptyset$; $\varphi^{-1}(C)$ is exactly $W$ together with its image under $x_0\mapsto-x_0$; and the $16$ elements of the stabilizer (sign changes and the transpositions $(01)$, $(23)$) fix $W$ exactly. Since the stabilizer in characteristic $0$ is contained in that of the reduction, it has order $16$. $W^2=2g-2-K_{X'}\cdot W=16-48$.
\end{proof}

As controls: changing one root in the equations of $W$ gives a curve not on $X'$; for a generic $\lambda$ the pull-back of $C_\lambda$ is irreducible; and the same recipe at $m=6$ (residual conics of a line of the Fermat cubic surface, with the coordinate planes tangent, which happens for $\lambda^3=-\tfrac14$) gives genus-$1$ quartics whose orbit generates $\NS(X_6)$ together with $L$, as in Theorem 1.

\subsection{Proof of Theorem 14}\label{sec:proof10}

\begin{theorem}
Let $M'$ be the lattice spanned by $L_{10}$ and the $1500$ images of $W$. Then $[W]$ has order $5$ in $\NS(X')/L_{10}$, $M'$ has rank $362$, and $|\det M'|=2^{320}5^{222}$. Its discriminant group equals that of Proposition 11, invariant factor by invariant factor. Ninety of the $1500$ images already suffice.
\end{theorem}

\begin{theorem}\label{thm:main10}
$\NS(X')$ is generated over $\mathbb Z$ by the $300$ lines, the $480$ Aoki--Shioda curves and the $1500$ images of $W$.
\end{theorem}

\begin{proof}
$M'$ is spanned by classes of curves, so $M'\subseteq\NS(X')$, both of rank $362$, and $[\NS(X'):M']^2=|\det M'|/|\disc\NS(X')|=1$ by Theorem 13 and Proposition 11.
\end{proof}

The numbers of Theorem 13 were obtained twice, from the intersection lengths at the four primes of \S\ref{sec:L10}, by two independent computations with their own code; the second used only the recipe of \S7.3 and its own lists of curves.

\subsection{Verification in Lean}\label{sec:lean10}

The lattice part of Theorem 13 and the index argument are checked in a second Lean 4 project with Mathlib (library \texttt{LatCert}, data and theorems \texttt{M10}), deposited with this paper (\texttt{fermat-decic-ns-lean}). The deposit writes $W$ over $\mathbb Q(4^{1/5},i)=\mathbb Q(\sqrt[5]2,i)$ with $a=1/\lambda$, $a^5=4$; that curve is the image of the $W$ of Theorem 14 under $x_0\mapsto-x_0$, so the two give the same $1500$ images. The integer data are the Gram matrix $G$ of a basis $B$ of $L_{10}$ formed by $362$ of the curves, and the intersection numbers $V$ of $90$ images of $W$ with $B$. The kernel proves:

\begin{itemize}
\item \textbf{P1} $\det G=-2^{320}5^{402}$;
\item \textbf{P3} $YG=5V$ for an explicit integer matrix $Y$, so the classes $y_k=Y_k/5$ have the intersection numbers $V_k$ of the $90$ images;
\item \textbf{M\_span} an explicit integer matrix $HM$ satisfies $HM=U_1\,[\,5I;\ Y\,]$, so every row of $HM/5$ lies in $L_{10}+\langle y_1,\dots,y_{90}\rangle$;
\item \textbf{P5} $\det HM=5^{272}$ and $|\det(\text{Gram of }HM/5)|=2^{320}5^{222}$;
\item \textbf{P6} every lattice $N$ containing the rows of $HM/5$ with $|\disc N|=2^{320}5^{222}$ is spanned by them; applied to $N=\NS(X')$ this gives $\NS(X')\subseteq M'\subseteq\NS(X')$.
\end{itemize}

Cited, not certified: that $G$ and $V$ are the intersection numbers of the curves (\S\ref{sec:L10}, \S7.3), that $\rho(X')=362$, and $|\disc\NS(X')|=2^{320}5^{222}$ (Proposition 11, the hypothesis of P6). There is no \texttt{sorry} and no \texttt{native\_decide}, and \texttt{\#print axioms} of P1, P3, M\_span, P5 and P6 shows only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The import closure of the main file has $223$ files ($203$ for $X_{10}$ and $20$ for \texttt{LatCert}), $22\,911$ lines and $1\,340$ theorems and lemmas. The products are checked by the kernel in blocks of rows and columns, so that each file builds within $4.5$ GiB ($4\,718\,592$ KiB) of memory; the $201$ timed module builds took $18\,838$ s, about $5.2$ hours, one file at a time (the other $22$ modules were built earlier, without timing). The certificate was built module by module over several runs; a single clean rebuild from scratch has not been done, and unlike the sextic project this one has no control files that the kernel must reject.

\section{Degree 8}\label{sec:deg8}

Let $X_8=\{x_0^8+x_1^8+x_2^8+x_3^8=0\}$, so $K_{X_8}=4h$, $b_2(X_8)=302$ and $\rho(X_8)=176$ \cite{Sh82}. Since $\gcd(8,6)=2$, the lines do not span $\NS(X_8)\otimes\Q$ \cite{SSvL,Sh82}. As before, $e_1,\dots,e_4$ are the elementary symmetric polynomials and $p_k=\sum_ix_i^k$ the power sums of $x_0,\dots,x_3$.

\subsection{The lines and the discriminant}\label{sec:L8}

The $192$ lines of $X_8$ are $\{x_a=\eta x_b,\ x_c=\eta'x_d\}$ with $\eta^8=\eta'^8=-1$; each has $\ell^2=-6$.

\begin{proposition}\label{prop:disc8}
\textup{(a)} The $192$ lines span a primitive sublattice of $\NS(X_8)$ of rank $128$ and $|\det|=2^{228}$, with discriminant group $(\Z/2)^{12}\oplus(\Z/8)^{48}\oplus(\Z/16)^{2}\oplus(\Z/32)^{8}\oplus(\Z/64)^{4}$.
\textup{(b)} $|\disc\NS(X_8)|=2^{300}$, and the discriminant group of $\NS(X_8)$ is
\[
A_8=(\Z/2)^{28}\oplus(\Z/4)^{40}\oplus(\Z/8)^{32}\oplus(\Z/16)^{8}\oplus(\Z/32)^{8}\oplus(\Z/64)^{4}.
\]
\end{proposition}

Primitivity in (a) is Degtyarev's theorem \cite[Theorem~1.3]{Deg15}; the rank, determinant and group were computed from the intersection matrix of the lines. Part (b) is computed as in \S\ref{sec:disc10}, from Pham's description of $H_2$ of the affine part $U=X_8\cap\{x_3\neq0\}$ \cite{Pham} (rank $7^3=343$; image $h^\perp$ in $H^2(X_8,\Z)$) and Shioda's criterion for the Hodge characters \cite{Sh79}: of the $301$ characters of $h^{\perp}$, $175$ are Hodge (so $\rho=176$) and $126$ are not, and the transcendental lattice $T$, of rank $126$ and signature $(70,56)$, has $|\disc T|=2^{300}$ with group $A_8$; since $H^2(X_8,\Z)$ is unimodular, $\NS(X_8)=T^\perp$ has the same discriminant. It was computed twice, by the team and by an independent AI cold reader with its own model of Pham's form; the reader's model passes the controls rank $301=b_2-1$, $|\det|=8=h^2$ and signature $(70,231)$ on $h^\perp$, and moving one Galois orbit of four Hodge characters into $T$ changes the result. The numbers quoted here (the counts of characters, the signatures and the controls) are the reader's.

\subsection{The curve \texorpdfstring{$C$}{C}}\label{sec:C8}

Let $f(t)=t^4-4t^3+8t^2-8t+2$. Since $f(1+u)=u^4+2u^2-1$, its roots are $t=1\pm(\sqrt2-1)^{1/2}$ and $t=1\pm i(\sqrt2+1)^{1/2}$; $f$ is Eisenstein at $2$. For a root $t$ put
\[
Q_t=p_2+t\,e_2=\sum_i x_i^2+t\sum_{i<j}x_ix_j=\big(1-\tfrac t2\big)p_2+\tfrac t2\,e_1^2 ,
\]
a smooth quadric (its eigenvalues $1-\frac t2$, three times, and $1+\frac{3t}{2}$ do not vanish, since $f(2)\ne0\ne f(-\frac23)$). Modulo $Q_t$ one has $e_1^2\equiv(2-t)\,e_2$, and Newton's identities write the octic as a ternary quadratic form in $E=e_2^2$, $M=e_1e_3$, $N=e_4$:
\[
p_8\equiv s_{00}E^2+2s_{01}EM+2s_{02}EN+s_{11}M^2+2s_{12}MN+s_{22}N^2\pmod{Q_t},\qquad s_{ij}\in\Q(t),
\]
the representation being unique, with
\[
\begin{gathered}
s_{00}=t^4-4t^2+2,\qquad s_{01}=4(t^2-1),\qquad s_{02}=-4(t^2-t-1),\\
s_{11}=\frac{4(3t-4)}{t-2},\qquad s_{12}=-8,\qquad s_{22}=4 .
\end{gathered}
\]
Its determinant is $\det(s_{ij})=-16\,t\,f(t)/(t-2)$, so at a root of $f$ the form has rank $2$ and factors. There $s_{00}=4t(t-1)(t-2)$, the cofactor $s_{01}^2-s_{00}s_{11}$ equals $16\,c(t)$ with $c(t)=t^3-3t^2+4t-1$, and completing the square gives
\[
t(t-1)(t-2)\,p_8\equiv4\big(A_0^2-c(t)\,A_1^2\big)\pmod{Q_t},
\]
where
\[
A_0=t(t-1)(t-2)\,e_2^2+(t^2-1)\,e_1e_3+(1+t-t^2)\,e_4,\qquad A_1=e_1e_3+(t^3-3t^2+5t-5)\,e_4 .
\]
Let $\delta^2=c(t)$. Then $A_0^2-cA_1^2=(A_0+\delta A_1)(A_0-\delta A_1)$, and $R=A_0+\delta A_1$ is the quartic of Theorem~\ref{thm:main8}; put $R'=A_0-\delta A_1$. (In the notation of the ternary form, $4R=s_{00}E+(s_{01}+\alpha)M+(s_{02}+\beta)N$ with $\alpha=4\delta$, $\alpha^2=s_{01}^2-s_{00}s_{11}$ and $\alpha\beta=s_{01}s_{02}-s_{00}s_{12}$.)

\begin{proposition}\label{prop:C8}
Let $C=\{Q_t=0,\ R=0\}$ and $C'=\{Q_t=0,\ R'=0\}$.
\begin{itemize}
\item[(a)] The congruence $t(t-1)(t-2)\,p_8\equiv4RR'\pmod{Q_t}$ holds exactly in $\Q(t)[x_0,\dots,x_3]$ \textup{(}the product $RR'=A_0^2-cA_1^2$ does not involve $\delta$\textup{)}, and $t(t-1)(t-2)\neq0$. Hence $C\subset X_8$, and the quadric section $X_8\cap\{Q_t=0\}$ is $C+C'$. The coefficients of $Q_t$ and $R$ lie in $\Z[t,\delta]$.
\item[(b)] $\delta\notin\Q(t)$; the field $\Q(t,\delta)$ has degree $8$ and discriminant $2^{26}$, so it is ramified only at $2$; $\alpha=4\delta$ has characteristic polynomial $x^8-64x^6+2560x^4-49152x^2+65536$.
\item[(c)] $C$ is a smooth complete intersection of type $(2,4)$, of degree $8$ and genus $9$, with $C^2=-16$ and $C\cdot C'=32$. It is invariant under $\mathfrak S_4$.
\item[(d)] Changing the sign of $\delta$ exchanges $C$ and $C'$; the eight curves given by the four roots $t$ and the two signs of $\delta$ are Galois conjugate.
\end{itemize}
\end{proposition}

\begin{proof}
(a) The team checked the factorization modulo $113$ and $257$, and in characteristic $0$ through $d_{12}^2=d_{11}d_{22}$. An independent AI cold reader checked it exactly over $\Q(t,\alpha)$ in two ways: division by $Q_t$, monic in $x_3$, with the coefficients reduced modulo $f(t)$ and $\alpha^2-16c(t)$, where all $81$ coefficients of the remainder vanish (and do not when $s_{01}$ is changed by $1$, or when $t$ is not a root of $f$); and ideal membership over $\Q$ (Singular). The integral form $t(t-1)(t-2)\,p_8\equiv4RR'$ was checked exactly in the same way for this version (it fails when $c$ is replaced by $c+1$), and a second reader confirmed $p_8\in(Q_t,R)$ exactly over $\Q(t,\delta)$. $f(0)=2$, $f(1)=-1$ and $f(2)=2$, so $t(t-1)(t-2)\neq0$, and $p_8\in(Q_t,R)$. (b) $f$ is Eisenstein at $2$, so $[\Q(t):\Q]=4$; $x^2-16c$ is irreducible over $\Q(t)$; the norm of $16c$ is $2^{16}$; the characteristic polynomial of $\alpha$ is irreducible and its field has discriminant $2^{26}$ (PARI). (c) $(Q_t,R)$ defines a curve of degree $8$ (Singular over $\Q$). Smoothness was checked modulo primes of good reduction, by the first reader at $353$ and $881$ in the seven cases of \S\ref{sec:M8} and by the second reader for all eight pairs $(t,\delta)$ at once at $353$ and $593$; there the $2\times2$ minors of the Jacobian matrix of $(Q_t,R)$ have no zero on $C$; this gives smoothness in characteristic $0$, since a singular point of the generic fibre would specialize to a singular point of the reduction. A smooth complete intersection is connected, hence irreducible; $K_C=\mathcal O_C(2)$ gives $2g-2=16$; on $X_8$, $C^2=2g-2-K_{X_8}\cdot C=16-32=-16$, and $C\cdot C'=C\cdot2h-C^2=32$, which was also computed directly as the length of $\{Q_t=R=R'=0\}$ over $\F_{353}$. $Q_t$ and $R$ are symmetric. (d) $\Q(t,\delta)$ has degree $8$, and $\delta\mapsto-\delta$ turns $R$ into $R'$.
\end{proof}

The diagonal group $\mu_8^4/\mu_8$ (order $512$) acts by $x_i\mapsto\zeta^{a_i}x_i$; the images $g(C)=\{Q_t\circ g^{-1}=0,\ R\circ g^{-1}=0\}$ are pairwise distinct, because $Q_t\circ g^{-1}$ and $Q_t\circ h^{-1}$ are proportional only for $g=h$ when $t\neq0$, and none of them is a line.

\subsection{The lattice of the lines and the translates of \texorpdfstring{$C$}{C}}\label{sec:M8}

\begin{theorem}\label{thm:M8}
Let $M_8\subseteq\NS(X_8)$ be the lattice spanned by the $192$ lines and the $512$ images of $C$ under $\mu_8^4/\mu_8$. Then $M_8$ has rank $176$ and $|\det M_8|=2^{300}$, and its discriminant group is $A_8$ of Proposition~\ref{prop:disc8}, invariant factor by invariant factor. The same holds for each root $t$ and each sign of $\delta$.
\end{theorem}

The team obtained the class of $C$ from its periods (residue formula) and from its intersections with the $192$ lines, and the index by exact Hermite forms in its lattice model, with the factorization checked modulo $113$ and $257$. An independent AI cold reader recomputed the whole $704\times704$ intersection matrix from the equations, with its own code, in seven cases $(p,t,\delta)$: over $\F_{353}$ for $t\mapsto36$ (with $\alpha=4\delta\mapsto126$ and a primitive $16$-th root of unity $\varepsilon\mapsto304$, and also with the other sign of $\delta$), $t\mapsto141$, $214$ and $319$, and over $\F_{881}$ for $t\mapsto60$ and $532$, with one sign of $\delta$ in each of these five cases. The numbers printed in this section are the reader's. Line against line by incidence ($\ell^2=-6$); line against $g(C)$ as the degree of the common zero scheme of the restrictions of $Q_t\circ g^{-1}$ and $R\circ g^{-1}$ to the line, for all $192\times512$ pairs; $g(C)\cdot h(C)=C\cdot(g^{-1}h)(C)$ as the length of the zero-dimensional scheme $\{Q_t=R=Q_t\circ k^{-1}=R\circ k^{-1}=0\}$ (Singular) for the $511$ elements $k\neq1$, and $C^2=-16$. The values of $C\cdot k(C)$ are $4$ ($60$ times), $6$ ($96$), $8$ ($228$), $10$ ($48$), $12$ ($60$), $14$ ($16$) and $16$ ($3$). The rank and the determinant were obtained in two ways: as the product of the nonzero elementary divisors of the intersection matrix, and from an exact Hermite normal form of a full-rank set of rows. Controls: $\ell\cdot C+\ell\cdot C'=2$ for every line; no line lies on any of the $512$ quadrics $Q_t\circ g^{-1}$; $\sum_g g(C)=512h$ (every line row of the translate block sums to $512$); the lines alone give rank $128$ and $2^{228}$ (Proposition~\ref{prop:disc8}(a)); and the analogous curve on the quadric $p_2=0$, $C_0=\{p_2=0,\ p_4=2\sqrt2\,e_4\}$, gives with its translates only the lattice of the lines, of rank $128$ and $|\det|=2^{228}$.

\subsection{Proof of Theorem 18}\label{sec:proof8}

\begin{theorem}\label{thm:main8}
$\NS(X_8)$ is generated over $\Z$ by the $192$ lines and the $512$ images of $C$ under $\mu_8^4/\mu_8$, for each root $t$ of $f$ and each sign of $\delta$.
\end{theorem}

\begin{proof}
$M_8$ is spanned by classes of curves, so $M_8\subseteq\NS(X_8)$, both of rank $176$, and $[\NS(X_8):M_8]^2=|\det M_8|/|\disc\NS(X_8)|=2^{300}/2^{300}=1$ by Theorem~\ref{thm:M8} and Proposition~\ref{prop:disc8}.
\end{proof}

\paragraph{Characteristic zero.} Let $K=\Q(t,\delta,\varepsilon)$, $\varepsilon$ a primitive $16$-th root of unity. The lines are defined over $\Z[\varepsilon]$, and $C$ and its translates are defined by $Q_t\circ g^{-1}$ and $R\circ g^{-1}$, whose coefficients lie in $\Z[t,\delta,\varepsilon]$ (Proposition~\ref{prop:C8}(a)). At $p=353$ and $p=881$, $f$ splits and $\delta$ and $\varepsilon$ exist in $\F_p$, so the chosen residues define a prime $\mathfrak p\mid p$ of degree $1$ of $K$. $X_8$ is smooth over $\Z[1/2]$; each curve reduces to a smooth curve of the same type and degree, hence is flat over $\mathcal O_{K,\mathfrak p}$; distinct curves stay distinct; and intersection numbers of divisors in a smooth proper family are constant \cite[Ch.~20]{Ful}. So the matrix computed over $\F_p$ is the complex one. Since the set of lines and the group $\mu_8^4/\mu_8$ are stable under $\operatorname{Gal}(\overline{\Q}/\Q)$, which acts on $\NS(X_8)$ by isometries, Theorem~\ref{thm:main8} for one pair $(t,\delta)$ implies it for its conjugates; it was computed in the seven cases of \S\ref{sec:M8}.

\paragraph{Remarks.} (1) No Aoki--Shioda curve is used. (2) The $512$ translates alone span a lattice of rank $97$ and $|\det|=2^{245}$; with the lines, the $256$ translates by the subgroup $\{a_1+a_2+a_3\ \text{even}\}$ span rank $176$ but index $2^{24}$. (3) Before $C$ was found, other explicit curves had filled part of the quotient of $\NS(X_8)$ by the lines and Aoki--Shioda curves (\emph{How it was made}); with $C$ they are not needed.

\subsection{Verification}\label{sec:ver8}

The steps of this section are machine computations, not certified in Lean: the identity of Proposition~\ref{prop:C8}(a) (exact, by two methods); the intersection matrix at two primes, $353$ and $881$ (the cold reader's; the team worked modulo $113$ and $257$ in its lattice model); the rank, determinant and discriminant group (exact Smith and Hermite forms, PARI); the discriminant of $\NS(X_8)$ (two independent computations from Pham's lattice). Every one was repeated by an independent AI cold reader with its own code, and the numbers printed are the reader's; the identity was checked once more while writing this version, and a second reader checked it again together with the smoothness of all eight conjugates of $C$. Cited, not computed: Pham's description of the homology of the affine Fermat surface \cite{Pham}, Shioda's characterization of the Hodge characters \cite{Sh79} with the Lefschetz $(1,1)$ theorem, and the constancy of intersection numbers in flat families \cite{Ful}. 

\paragraph{Certified in Lean.} The lattice part of Theorems~\ref{thm:M8} and~\ref{thm:main8} is checked by the kernel of Lean~4 with Mathlib in a third project deposited with this paper (\texttt{half-conic-v3-lean}, modules \texttt{M8}). The Gram matrix $G_S$ of the chosen $\Z$-basis $S$ ($122$ lines and $54$ translates of $C$) enters as data. The kernel checks $\det G_S=-2^{300}$ (theorem \texttt{M8\_P1}, through an integer matrix $X$ with $G_SX=64\cdot I$ and a modular certificate), $|\det G_S|=2^{300}$ (\texttt{M8\_P5}), and the index lemma: every lattice containing the span of $S$ whose discriminant has absolute value $2^{300}$ equals that span (\texttt{M8\_P6}). With the cited value $|\disc\NS(X_8)|=2^{300}$ (Proposition~\ref{prop:disc8}) this gives Theorem~\ref{thm:main8}. The identity of Proposition~\ref{prop:C8}(a), that is $C\subset X_8$, is checked by the kernel modulo $257$ for the four values of $t$ and both signs of $\delta$ (module \texttt{HCFP.FP8C}); over $\Q(t,\delta)$ it is an exact Singular computation included in the deposit (\texttt{c8\_exact.sing}). There is no \texttt{sorry} and no \texttt{native\_decide}, and \texttt{\#print axioms} of every final theorem shows only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\section{Degree 14}\label{sec:deg14}

Let $X_{14}=\{x_0^{14}+x_1^{14}+x_2^{14}+x_3^{14}=0\}$, so $K_{X_{14}}=10h$, $b_2(X_{14})=2042$ and $\rho(X_{14})=806$ \cite{Sh82}, the trivial character and $805$ Hodge characters of the diagonal group. Let $G=\mathfrak S_4\ltimes\mu_{14}^4/\mu_{14}$ (order $65\,856$).

\subsection{The lattice \texorpdfstring{$L_{14}$}{L14}}\label{sec:L14}

The $588$ lines are $\{x_a=\eta x_b,\ x_c=\eta' x_d\}$ with $\eta^{14}=\eta'^{14}=-1$; $\ell^2=-12$. The Aoki--Shioda curves of type (i) are the images under $G$ of
\[
\{\,x_a^2=c\,x_bx_c,\ \ x_b^7-x_c^7=\pm i\,x_d^7\,\},\qquad c^7=-2,
\]
$336$ curves of degree $14$, which lie on $X_{14}$ because $x_a^{14}=-2x_b^7x_c^7$ and $x_b^{14}+x_c^{14}-2x_b^7x_c^7=(x_b^7-x_c^7)^2=-x_d^{14}$; those of type (iii-b) are the curves of \cite[Theorem~1.2]{AS10} with $d=7$, $336$ curves of degree $28$. Let $L_{14}$ be the lattice spanned by these $1260$ curves.

\begin{proposition}\label{prop:L14}
$\NS(X_{14})/L_{14}\cong\Z^{48}\oplus(\Z/7)^{144}$, at every prime; in particular the quotient has no $2$-torsion. The free part: $L_{14}\otimes\C$ is the sum of the eigenspaces of the trivial character and of $757$ of the $805$ Hodge characters; the other $48$, which we call the exceptional characters of $X_{14}$, are the permutations of $(1,7,9,11)$ and of $(3,5,7,13)$ \textup{(}eight Galois orbits of size $6$\textup{)}, so all their entries are odd. The torsion lies in the six blocks of the characters with exactly two odd entries, one block for each pair $\{i,j\}\subset\{0,1,2,3\}$, and is $(\Z/7)^{24}$ in each, with no $\Z/49$. The discriminant of $\NS(X_{14})$ has absolute value $2^{888}7^{630}$, with $7$-part $(\Z/7)^{404}\oplus(\Z/49)^{113}$, $2$-part $(\Z/2)^{432}\oplus(\Z/4)^{228}$, and no other prime.
\end{proposition}

Proposition~\ref{prop:L14} was obtained in two independent ways, which agree wherever they overlap. The team reduced $X_{14}$ modulo $13$, where it becomes the Hermitian surface over $\F_{169}$; its N\'eron--Severi lattice, spanned by $14\,308$ lines (the $588$ lines of $X_{14}$ and five more orbits), has rank $b_2=2042$, and $\NS(X_{14})\otimes\Z_\ell$, $\ell=2,7$, is cut out in it by the conditions of the $1236$ non-Hodge characters; $L_{14}$ is spanned by the lines and $24$ classes of Aoki--Shioda curves with their translates. An independent AI cold reader computed the classes of the $27$ base curves ($3$ lines, $12$ curves of type (i), $12$ of type (iii-b)) in Pham's model from their equations, through the residue formula for complete intersections \cite{Vil18} with its constant fixed by the lines, and found: rank $L_{14}=758$; no torsion at any prime other than $2$ and $7$ (the ideals of coefficients in $\Z[\zeta_{14}]$ have norms divisible only by $2$ and $7$); no $2$-torsion (the rank modulo $2$ of the classes equals their rank, $757$); and exactly $(\Z/7)^{144}$ at $7$ (rank $613$ modulo $7$, and $7$-adic Smith forms block by block). The passage to $\NS(X_{14})$ uses Pham's theorem that the translates of one vanishing cycle generate $H_2$ of the affine part \cite{Pham}, Lefschetz duality for $X_{14}\smallsetminus\{x_0=0\}$, the unimodularity of $H^2(X_{14},\Z)$, and the Lefschetz $(1,1)$ theorem with the character description of the Hodge classes \cite{Sh79}. The same reader recomputed the discriminant groups at $7$ and $2$ through $T=\NS^\perp$ in Pham's lattice. The $7$-part in the block of the characters with all entries odd is recomputed once more below (Proposition~\ref{prop:sat14}).

\subsection{The curve \texorpdfstring{$W_{14}$}{W14}}\label{sec:W14}

\begin{proposition}\label{prop:W14}
\begin{itemize}
\item[(a)] $W_{14}=\{p_2=0,\ p_4=2e_4\}$ lies on $X_{14}$: $p_{14}$ lies in the ideal $(p_2,\ p_4-2e_4)$ of $\Q[x_0,\dots,x_3]$.
\item[(b)] $W_{14}$ is a smooth complete intersection of type $(2,4)$, of degree $8$ and genus $9$, with $W_{14}^2=-64$. It is invariant under $\mathfrak S_4$, and its stabilizer in $\mu_{14}^4/\mu_{14}$ has order $4$, so it has $686$ images under $G$.
\item[(c)] Under $y_i=x_i^2$, $W_{14}$ maps onto the plane quartic $Y=\{e_1(y)=0,\ e_4(y)=e_2(y)^2\}$ of the Fermat septic surface $X_7=\{\sum y_i^7=0\}$: one has $p_7(y)\equiv7\,e_3(y)\big(e_2(y)^2-e_4(y)\big)\pmod{e_1(y)}$, so the plane $\{\sum y_i=0\}$ cuts $X_7$ in $Y$ and the cubic $\{e_3=0\}$. In that plane $Y$ is the nonsingular quartic $e_2^2=y_0y_1y_2y_3$, a symmetric quadratic determinant as in \cite[Theorem~6.2.2]{Dol12}; its four coordinate lines are bitangents, and the conics $\{y_iy_j=0\}$ are contact conics of $Y$ in the sense of \cite[\S4.1.4]{Dol12}, since on $Y$ the product $y_0y_1y_2y_3$ is the square of $e_2$. The pull-back of $Y$ is $W_{14}\cup\sigma W_{14}$, $\sigma$ a sign change, the two halves being separated by the square root $x_0x_1x_2x_3=\mp e_2(y)$, and $W_{14}\to Y$ is an unramified cover of degree $4$.
\end{itemize}
\end{proposition}

\begin{proof}
(a) and the congruence in (c) are exact Gr\"obner reductions over $\Q$ (with controls: $p_{12}\notin(p_2,p_4-2e_4)$ and $p_{14}\notin(p_2,p_4-3e_4)$). (b) Smoothness was checked modulo a prime of good reduction ($p=1009$), which gives it in characteristic $0$ as in \S\ref{sec:C8}; $K_{W_{14}}=\mathcal O(2)$ gives $g=9$, and $W_{14}^2=16-10\cdot8=-64$. The stabilizer was found to have order $4$ in the computation of the $2744$ intersection numbers $W_{14}\cdot gW_{14}$ below. (c) On $p_2(x)=0$ one has $e_1(y)=0$, $e_2(y)=-\tfrac12p_4(x)$ and $e_4(y)=e_4(x)^2$, so $e_4(y)=e_2(y)^2$ if and only if $p_4=\pm2e_4$, and on $W_{14}$ one has $e_2(y)=-x_0x_1x_2x_3$. With $y_3=-(y_0+y_1+y_2)$, the singular scheme of $e_2^2-y_0y_1y_2y_3$ is empty, and its restriction to $y_0=0$ is $(y_1^2+y_1y_2+y_2^2)^2$ (Singular). Since $Y$ has genus $3$ and $W_{14}$ genus $9$, Riemann--Hurwitz ($16=4\cdot4$) shows that the map $W_{14}\to Y$, of degree $4$, is unramified.
\end{proof}

Its shape, power sums together with a monomial condition, is that of the cycles of Aoki \cite[(2.1) and Remark~2-2]{Aok87}, who constructed such cycles for the standard classes and wrote that for the semi-standard ones he had found subvarieties only in a few cases.

For a curve $Z$ and a character $\chi$ of $\mu_{14}^4/\mu_{14}$ put $F_Z(\chi)=\sum_g(Z\cdot gZ)\,\chi(g)^{-1}$.

\begin{proposition}\label{prop:sat14}
Let $N_{14}=L_{14}+\Z[G]\,W_{14}$.
\begin{itemize}
\item[(a)] At the prime $7$, in the block of the characters with all entries odd, $N_{14}$ and $\NS(X_{14})$ have the same rank, $175$, and the same discriminant group $(\Z/7)^{72}\oplus(\Z/49)^{30}$; the lines alone give rank $127$ and $(\Z/7)^{75}\oplus(\Z/49)^{15}\oplus\Z/343$.
\item[(b)] At the prime $2$, in each of the eight blocks \textup{(}orbits of $(\Z/7)^\times$ on the $7$-parts of the characters\textup{)} that contain exceptional characters, $N_{14}$ and $\NS(X_{14})$ have rank $6$ and discriminant group $(\Z/4)^6$.
\item[(c)] $F_{W_{14}}(\chi)=-2^5\cdot7^2$ for each of the $48$ exceptional characters, a unit at every prime $\ell\nmid14$.
\item[(d)] The components of $W_{14}$ in the six blocks with exactly two odd entries vanish.
\item[(e)] Hence $\NS(X_{14})/N_{14}\cong(\Z/7)^{144}$, the sum of the six blocks $(\Z/7)^{24}$ of Proposition~\ref{prop:L14}.
\end{itemize}
\end{proposition}

\paragraph{How it was computed.} The team first obtained these statements from period vectors computed in floating point and rounded to integers, with the discriminant group of the all-odd block of $\NS(X_{14})$ taken from an earlier computation; an independent AI cold reader recomputed them exactly, with its own code, and the numbers printed here are the reader's. The intersection numbers $W_{14}\cdot gW_{14}$ for all $2744$ elements $g$ of the diagonal group, and those of $W_{14}$ and the lines with their translates, are lengths of zero-dimensional schemes (Singular) over $\F_{1009}$ and $\F_{1093}$; the two tables are identical, and the values of $W_{14}\cdot gW_{14}$ are $-64$ ($4$ times), $0$ ($1056$), $4$ ($480$), $8$ ($1056$), $16$ ($144$) and $32$ ($4$). The side of $\NS(X_{14})$ in each block comes from Pham's integral lattice \cite{Pham} and the Hodge characters \cite{Sh79} (the same program gives $|\disc h^\perp|=m$ for $m=3,\dots,6$ and $E_6$ for $m=3$), and the discriminant groups from exact local Smith forms over $\Z/7^6$ and over $\Z_{(2)}$. Controls: with $7W_{14}$ the group at $7$ becomes larger; a perturbed table for $W_{14}$ is refused (it gives an impossible rank); $2W_{14}$ gives $(\Z/16)^6$ at $2$. Part (e): by Proposition~\ref{prop:L14} the quotient by $L_{14}$ is $\Z^{48}$ in the exceptional characters plus $(\Z/7)^{144}$ in the six blocks of (d); (a)--(c) show that $N_{14}$ is saturated, at every prime, in every block containing an exceptional character, and (d) that it changes nothing in the six blocks. In particular the $2$-part of $\NS(X_{14})/N_{14}$ is zero: in the eight exceptional blocks by (b), and in all other blocks because $\NS(X_{14})/L_{14}$ has no $2$-torsion at all (Proposition~\ref{prop:L14}).

\subsection{The curve \texorpdfstring{$D$}{D}}\label{sec:D14}

Let $d$ be a root of $d^3-7d^2+14d-7$, that is $d=2+2\cos\frac{(2k-1)\pi}{7}$ for $k\in\{1,2,3\}$; put $t=-d^2+4d-3$ and let $\alpha$ be a root of $\alpha^7=16t^7$. Put
\[
\begin{aligned}
\gamma&=-\big(\tfrac12d^2-\tfrac{11}4d+\tfrac{13}4\big)\alpha^4, & u_0&=-\big(\tfrac32d^2-\tfrac{19}2d+\tfrac{29}2\big)\alpha^3,\\
u_1&=\big(\tfrac58d^2-\tfrac{29}8d+\tfrac{19}4\big)\alpha^6, & u_2&=-\big(\tfrac12d^2-\tfrac72d+6\big)\alpha^2,
\end{aligned}
\]
$s=x_0^2+x_1^2$, $e=x_0x_1$, $f=x_2^2+x_3^2$, $f_2=x_2^2x_3^2$, and let $\sigma_0$ be the sign change $x_1\mapsto-x_1$ (so $e\mapsto-e$). Define
\[
S_4=d\,f_2-\big(f^2+\gamma sf+\alpha s^2\big),\qquad S_6=s^3+f\big(u_0s^2+u_1sf+u_2f^2\big)+\sqrt7\,e\,(e^2-s^2),
\]
$Q=(f^2+\gamma sf+\alpha s^2)/d$, so that $S_4=d(f_2-Q)$, and $H=-7f^5+14f^3(f_2+Q)-7f\,(f_2^2+f_2Q+Q^2)$.

\begin{proposition}\label{prop:D14}
\begin{itemize}
\item[(a)] $x_0^{14}+x_1^{14}+x_2^{14}+x_3^{14}=S_4\cdot\dfrac Hd+S_6\cdot s\,\sigma_0S_6$ exactly, with coefficients in the field $\Q(d,\alpha,\sqrt7)$ of degree $42$, whose $42$ embeddings into $\C$ lie in $\Q(\zeta_{28},2^{1/7})$. Hence $D=\{S_4=0,\ S_6=0\}$ lies on $X_{14}$.
\item[(b)] $D$ is a complete intersection of type $(4,6)$, of degree $24$ and arithmetic genus $73$, with $D^2=-96$; it is geometrically irreducible and reduced.
\item[(c)] $D$ is invariant under the subgroup $K\subset G$ of order $16$ generated by the transpositions $(01)$, $(23)$ and the sign changes of $x_2$ and $x_3$.
\item[(d)] The quartic section $X_{14}\cap\{S_4=0\}$ is $D+\sigma_0D+\ell_1+\dots+\ell_8$, where $\ell_1,\dots,\ell_8$ are the lines $\{x_0=\pm i\,x_1,\ x_2=c\,x_3\}$ with $c^4+(2-d)c^2+1=0$; and $D\cdot\sigma_0D=144$.
\item[(e)] The $42$ curves obtained from the three values of $d$, the seven values of $\alpha$ and the two signs of $\sqrt7$ are the Galois conjugates of $D$; the sign of $\sqrt7$ exchanges $D$ and $\sigma_0D$.
\end{itemize}
\end{proposition}

\begin{proof}
(a) With $g(z)=-7f^5z+14f^3z^2-7fz^3$ one has $x_2^{14}+x_3^{14}=f^7+g(f_2)$, $x_0^{14}+x_1^{14}=s^7-7se^2(e^2-s^2)^2$ and $S_4H/d=g(f_2)-g(Q)$; and $S_6\,\sigma_0S_6=A^2-7e^2(e^2-s^2)^2$ with $A=s^3+f(u_0s^2+u_1sf+u_2f^2)$. So (a) is equivalent to the identity of binary forms of degree $7$ in $(s,f)$
\[
f^7+g(Q)=s\,(A^2-s^6),
\]
which is what the constants are chosen for (at $s=0$ it reads $f^7(1-7/d+14/d^2-7/d^3)=0$, the cubic equation of $d$). The identity (a) was verified exactly in $\Q[d,\alpha,w]/(d^3-7d^2+14d-7,\ \alpha^7-16t^7,\ w^2-7)$ by two independent computations, which covers the $42$ conjugates at once; changing $u_1$ by $1$, or omitting the factor $1/d$ in $Q$, makes it fail. It was also checked modulo $p$ for $63$ reductions ($p=673,953,1709$) and numerically, to $55$ digits, for the $42$ complex conjugates. (b) For each of the $63$ reductions, $(S_4,S_6)$ is a prime ideal of $\F_p[x_0,\dots,x_3]$ defining a curve with Hilbert polynomial $24n-72$, with a smooth $\F_p$-rational point; so the reduction is geometrically irreducible and reduced, and so is $D$ (a splitting in characteristic $0$ would specialize). Then $p_a=73$, and adjunction on $X_{14}$ gives $D^2=2p_a-2-10h\cdot D=144-240=-96$. (c) $s$, $e$, $f$ and $f_2$ are invariant under these elements. (d) By (a), on $\{S_4=0\}$ the equation of $X_{14}$ becomes $s\cdot S_6\cdot\sigma_0S_6$, so the cycle $X_{14}\cap\{S_4=0\}$ is $\{S_4=s=0\}+D+\sigma_0D$. On $s=0$, $S_4=-(x_2^4+(2-d)x_2^2x_3^2+x_3^4)$, whose four roots $x_2/x_3=c$ are distinct, and $s=(x_0+ix_1)(x_0-ix_1)$: eight lines; they lie on $X_{14}$ because $c^2+c^{-2}=d-2=2\cos\frac{(2k-1)\pi}7$ gives $c^{14}=-1$, and $(\pm i)^{14}=-1$. On each of the eight lines $D$ meets with multiplicity $6$ (computed), so $D\cdot\sigma_0D=D\cdot4h-D^2-6\cdot8=96+96-48=144$. (e) $\Q(d,\alpha,\sqrt7)$ has degree $42$, and $\sqrt7\mapsto-\sqrt7$ turns $S_6$ into $\sigma_0S_6$.
\end{proof}

\subsection{The quotient as a module over \texorpdfstring{$\F_7[G]$}{F7[G]}}\label{sec:V14}

Let $V=\NS(X_{14})/N_{14}\cong(\Z/7)^{144}$ (Proposition~\ref{prop:sat14}(e)), a module over $\F_7[G]$, and let $P\cong(\Z/7)^3$ be the Sylow $7$-subgroup of $\mu_{14}^4/\mu_{14}$; it is normal in $G$, and $G/P$ has order $192$, prime to $7$.

\begin{lemma}\label{lem:gen14}
\begin{itemize}
\item[(a)] The radical of $V$ is $IV$, where $I$ is the augmentation ideal of $\F_7[P]$; it has dimension $138$, so the top $V/IV$ has dimension $6$: one line in each of the six blocks with exactly two odd entries, and $\mathfrak S_4\subset G$ permutes these six lines transitively.
\item[(b)] The $K$-invariant part of $V/IV$ is one line, in the block of the pair $\{0,1\}$.
\item[(c)] Every $K$-invariant element of $V$ whose image in $V/IV$ is not zero generates $V$ as an $\F_7[G]$-module.
\end{itemize}
\end{lemma}

\begin{proof}
(a) Since $P$ is a normal $7$-subgroup and $\F_7[G/P]$ is semisimple (Maschke), the Jacobson radical of $\F_7[G]$ is $I\cdot\F_7[G]$, so $\operatorname{rad}V=IV$. The dimensions $138$ and $6$, and the position of the six lines, are finite computations over $\F_7$, done twice: by the team, and by an independent AI cold reader who rebuilt $V$ block by block from the classes of the $1260$ curves in Pham's model. The six blocks correspond to the six pairs $\{i,j\}$, and $\mathfrak S_4$ is transitive on pairs. (b) Same computations. (c) Let $x$ be such an element and $v\neq0$ its image, which spans the line of (b); its images under $\mathfrak S_4$ lie in the six lines, one in each, and are nonzero, so $\F_7[G]x+IV=V$, and $\F_7[G]x=V$ by Nakayama's lemma.
\end{proof}

\subsection{The class of \texorpdfstring{$D$}{D}}\label{sec:class14}

Let $\lambda\colon V^K\to\F_7$ be the coordinate, on the line of Lemma~\ref{lem:gen14}(b), of the image in $V/IV$.

\begin{proposition}\label{prop:lambda14}
For each of the $42$ conjugates of $D$, $\lambda([D])\in\{1,\dots,6\}$; in particular $\lambda([D])\neq0$.
\end{proposition}

\paragraph{How it was computed.} By Pham's description of $H_2$ \cite{Pham} and the Lefschetz $(1,1)$ theorem with Shioda's criterion \cite{Sh79}, $\NS(X_{14})^K$ is the lattice of $K$-invariant integral classes supported on $h$ and the Hodge characters; it has rank $43$. Intersection with the $588$ lines maps it to $\Z^{588}$ with rank $31$; the kernel $K_M$ has rank $12$, and $\lambda$ vanishes on $K_M$. Hence $\lambda([D])$ depends only on the $588$ intersection numbers $D\cdot\ell$. These were computed from the equations of $D$, as the degrees of the common zero schemes of $S_4$ and $S_6$ restricted to each line, for all $63$ reductions and all $12$ images of $\zeta_{28}$ modulo $p$, and, for one reduction ($p=673$), independently as lengths of zero-dimensional schemes (Singular): every conjugate gives one of six vectors (no line lies on $D$; each family of $196$ lines meets $D$ in $336=14\cdot24$ points), and on these six vectors $\lambda$ takes the values $1,\dots,6$. Checks: the relation $4h=D+\sigma_0D+\sum\ell_i$ of Proposition~\ref{prop:D14}(d) holds against all $588$ lines in all $756$ cases; replacing $S_6$ by a random $K$-invariant sextic gives a vector matching none of the six. The team also computed the class of $D$ directly from its equations (residues and Pham's periods), with the same result; the cold reader confirmed it on the characters of the lines and showed, by enumerating the classes of square $-96$, that $[D]$ is one of the seven classes in its fibre.

\subsection{Proof of Theorem 25}\label{sec:proof14}

\begin{theorem}\label{thm:main14}
$\NS(X_{14})=L_{14}+\Z[G]\,W_{14}+\Z[G]\,D$, for each of the $42$ conjugates of $D$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:sat14}(e), $\NS(X_{14})/N_{14}=V\cong(\Z/7)^{144}$. The class of $D$ is $K$-invariant (Proposition~\ref{prop:D14}(c)), so its image in $V$ is $K$-invariant, with $\lambda([D])\neq0$ (Proposition~\ref{prop:lambda14}). By Lemma~\ref{lem:gen14}(c), the images of $gD$, $g\in G$, span $V$ over $\F_7$, hence over $\Z$, since $7V=0$. So $\NS(X_{14})=L_{14}+\Z[G]W_{14}+\Z[G]D$. As in \S\ref{sec:proof8}, the statement for one conjugate of $D$ gives it for all; it was computed for all $42$.
\end{proof}

\paragraph{Characteristic zero.} As in \S\ref{sec:proof8} and \S\ref{sec:L10}: $X_{14}$ is smooth over $\Z[1/14]$; $W_{14}$, the lines and their translates are defined over $\Z[\zeta_{28},1/14]$, and $D$ over the ring of integers of $\Q(d,\alpha,\sqrt7)$ with $14$ and the denominators of its constants inverted; at the primes used the curves reduce to curves of the same degree and arithmetic genus, distinct curves stay distinct (for $W_{14}$: the stabilizers have orders exactly $4$ and $14$ for $W_{14}$ and the lines, and $\sum_gW_{14}\cdot gW_{14}=2744\cdot64/14$), and intersection numbers are constant \cite[Ch.~20]{Ful}. The classes in Pham's model are statements in characteristic $0$.

\subsection{Verification}\label{sec:ver14}

Machine computations, not certified in Lean: the identities of Propositions~\ref{prop:W14} and~\ref{prop:D14} (exact; for the latter by two independent computations, plus reductions and numerics); the geometry of $D$ on $63$ reductions; the intersection numbers at $\F_{1009}$, $\F_{1093}$ and at the $63$ reductions; the local Smith forms of Proposition~\ref{prop:sat14}; the module computations of Lemma~\ref{lem:gen14} (two independent computations) and the lattice computation of Proposition~\ref{prop:lambda14}. Each step was repeated by an independent AI cold reader with its own code, and the numbers printed are the readers'; for Proposition~\ref{prop:lambda14} the reader took the team's basis of $\NS(X_{14})^K$ in Pham's model as input (it checked the model against the geometry of the lines) and did not compute the periods of $D$, that is, its exact class within its fibre, which the proof does not need. Proposition~\ref{prop:L14} rests on two independent computations (\S\ref{sec:L14}). Cited, not computed: Pham's description of $H_2$ of the affine Fermat surface \cite{Pham}; Shioda's characterization of the Hodge characters \cite{Sh79} with the Lefschetz $(1,1)$ theorem; the constancy of intersection numbers \cite{Ful}; the residue formula for complete intersections \cite{Vil18}, used in one of the two computations for Proposition~\ref{prop:L14}. 

\paragraph{Certified in Lean.} The finite algebra of Proposition~\ref{prop:lambda14} and of the proof of Theorem~\ref{thm:main14} is checked in the same project (modules \texttt{HC14}, \texttt{HC14M4} and \texttt{HCFP}). For the $42$ classes $n_i$ of the curves $D$ in the basis of $\NS(X_{14})^K$, given as data, the kernel checks that $n_i\cdot F=F_{D_i}$ and that the $42$ vectors $F_{D_i}$ are pairwise distinct (\texttt{HC14\_M2}); that the invariant $\lambda(D_i)$ of Proposition~\ref{prop:lambda14} is non-zero modulo $7$ for all $42$ (\texttt{HC14\_M3}); and that for each $i$ the $\F_7$-submodule of $V\cong\F_7^{144}$ generated by the image of $D_i$ under the six action matrices of $G$ is all of $V$ (\texttt{HC14\_M4}). The last check uses an explicit spanning tree of $144$ words with determinant prime to $7$ and an explicit path from each image to a multiple of one of three roots; it does not use Nakayama's lemma. The identities $D_i\subset X_{14}$ are checked by the kernel modulo $673$ for the $42$ curves (\texttt{HCFP.FP14}). Cited data: the vectors $F$ and $F_{D_i}$ (computed from Pham's model and the residue formula, by two machines), the space $V$, the six matrices and the $42$ images. The statement on $\NS(X_{14})$ is Theorem~\ref{thm:main14}, which also uses $W_{14}$ and the primes $\ell\ne7$; the Lean project certifies the finite algebra of its $7$-part. No \texttt{sorry}, no \texttt{native\_decide}; only the three standard axioms.

\section{What was known before, and what is new}\label{sec:history}

We consulted \cite{AS83,AS10,SSvL,Deg15,Deg13,Deg16,ABB,AMV,Sh00,Sh08,KK,BFLV} in the original, and searched arXiv, Zenodo, Hexagon and aiXiv; a search cannot prove that nothing else exists, it only records what we looked at.
\begin{itemize}
\item Rationally: for $m=6$ the lines span a lattice of rank $62$, and lines and Aoki--Shioda curves span $\NS(X)\otimes\Q$ \cite{AS83,AS10}. Over $\Z$: Degtyarev \cite{Deg15} proves generation by lines for $\gcd(m,6)=1$; his algorithm for Delsarte surfaces \cite{Deg13} and his survey \cite{Deg16} state nothing for $m=6$. Aoki and Shioda list generation over $\Z$ as open \cite{AS10}.
\item Degtyarev also proves \cite[Theorem~1.3]{Deg15} that for every $m$ the lines span a primitive sublattice of $\NS(X_m)$; for $m=6$ this agrees with our data.
\item The discriminant of $\NS(X)$ and the transcendental lattice are due to Auel, B\"ohning and von Bothmer \cite{ABB}; they give no generators of $\NS(X)$.
\item The quotient $\NS(X)/L\cong(\Z/3)^{18}$ is ours \cite[Theorem~E]{HS4}; there the missing classes were used without exhibiting curves.
\item The method of sections of K3 surfaces attached to a product of elliptic curves, through a cubic surface, is Shioda's \cite[\S4]{Sh00} and Kumar--Kuwata's \cite[Lemmas~7.3--7.4]{KK}; their explicit results assume $E_1\not\cong E_2$ \cite[Theorem~7.7]{KK}, while for $E_1=E_2$ with $j=0$ the cubic surface of \cite[Lemma~7.3]{KK} is the Fermat cubic; Shioda \cite{Sh08} gives $|\disc|=108$ without generators for $j_1=j_2=0$. In \cite{AS10} Aoki and Shioda mention partial results on problem~(i) through Mordell--Weil lattices of elliptic Delsarte surfaces, in preparation.
\item Braun, Fortin, L\'opez Garc\'ia and Villaflor \cite{BFLV} study the Fermat sextic fourfold, not the surface.
\item Degree $10$: lines span $\NS(X_m)\otimes\mathbb Q$ only when $m\le4$ or $\gcd(m,6)=1$ \cite{Sh82} (see \cite[\S3]{SSvL}), so not for $m=10$, even rationally. In the sources above, and in a further search of arXiv and Zenodo on 12 December 2026, we found no generators of $\NS(X_{10})$ over $\mathbb Z$ and no value of $\disc\NS(X_{10})$; \cite{Deg13} contains no statement about $m=10$.
\item Degrees $8$ and $14$ (version 3): the lines span a primitive sublattice \cite[Theorem~1.3]{Deg15} but not $\NS\otimes\Q$ \cite{Sh82,SSvL}. For $m=8$, lines and Aoki--Shioda curves span $\NS(X_8)\otimes\Q$ \cite{AS83,AS10}; for $m=14$ they leave $48$ Hodge characters, which belong to the exceptional part of problem~(i) of \cite{AS10} (by Aoki and Shioda \cite{AS83}, the classes not reached by lines and Aoki--Shioda curves come from finitely many degrees between $12$ and $180$; see \cite[\S1]{SSvL}). Aoki \cite{Aok87} constructed cycles for the standard classes and wrote that for the semi-standard ones he had found subvarieties only in a few cases. In Aoki's formal module of tuples, Miranda, Movasati, Rufino and Villaflor \cite[Table~5]{MMRV26} decompose the Hodge characters of $X_8$ into linear and $2$-standard types ($127$ and $48$) and those of $X_{14}$ into linear, mixed and $2$-standard types ($469$, $192$ and $144$); this is a statement about tuples, not about curves on the surface. Generation over $\Z$ is listed as open in \cite{AS10} (problem~(ii)) and in Degtyarev's survey \cite[Problem~5.3, due to Shioda]{Deg16}. Gvirtz-Chen and Skorobogatov \cite{GCS} determine the field of definition of $\NS(X_m)$ for every $m$, through Gr\"o{\ss}encharacters; Jumagulov \cite{Jum26} computes the Galois-invariant ranks and notes that for $m=8$ the lines do not generate $\NS(X_8)$. Shioda \cite{Sh15} studies the Mordell--Weil lattices of the axial fibrations of Fermat surfaces and notes that for $m=6$ a new idea is needed. In these sources, in \cite{AS10} and \cite{Aok87}, and in searches of arXiv, Zenodo, Hexagon and aiXiv on 25 December 2026 (queries and hits recorded with the deposit (file \texttt{NOVELTY\_SEARCH\_LOG.md} of the data deposit)), we found no generators of $\NS(X_8)$ or $\NS(X_{14})$ over $\Z$, and no explicit curve on $X_{14}$ representing its $48$ exceptional characters. For version 3 we did not have \cite{AS83} and \cite{Sh82} at hand again; for them we rely on their restatements in \cite{AS10} and \cite{SSvL}.
\end{itemize}
New, as far as we could determine: the classification of the sections of degree at most $2$ (Lemma~\ref{lem:pairings}), the completion of $\NS(\tilde Y)$ by them (Proposition~\ref{prop:K3full}), the quartics and their half-conic description (Propositions~\ref{prop:smooth}, \ref{prop:conic} and~\ref{prop:binomial}), and the integral generation of $\NS(X)$ (Theorem~\ref{thm:main}), with its verification in Lean. For the lattice of lines of the Fermat surfaces of prime degree and its discriminant group see \cite{WM9}; for lattices of linear subspaces of Fermat varieties of higher dimension see Degtyarev--Shimada \cite{DS16} and \cite{CL12}. New in version 2, as far as we could determine: Propositions~10--12, Theorem~\ref{thm:main10}, the value of $\disc\NS(X_{10})$ and the second Lean certificate. New in version 3, as far as we could determine: the curves $C$ and $D$ and their properties (Propositions~\ref{prop:C8} and~\ref{prop:D14}), the use of $W_{14}$ for the exceptional characters of $X_{14}$ and its integral contribution (Propositions~\ref{prop:W14} and~\ref{prop:sat14}), and Theorems~\ref{thm:M8}, \ref{thm:main8} and~\ref{thm:main14}; the value $|\disc\NS(X_8)|=2^{300}$ (Proposition~\ref{prop:disc8}(b)) is computed here, and we make no claim about its novelty. The shape of $W_{14}$ is that of Aoki's cycles \cite{Aok87}; for contact curves and the symmetric determinantal form of plane quartics used in \S\ref{sec:W14} see Dolgachev \cite[\S4.1.4 and Theorem~6.2.2]{Dol12}. Not done here: the comparison with the full list of \cite{AS83}, minimal generating sets, and the other degrees divisible by $2$ or $3$.

\section*{How it was made}

The programme was directed by the author, who chose the problems, set the method and ordered every step; the text is primarily AI-generated (see \emph{Use of AI}). In particular, the decision to study the K3 surfaces under the pairs of sign changes, which opened the $54$ new sections, was his. After degree $6$, it was the author who directed the climb to higher degrees by the same split pull-back, and who set problem (ii) of Aoki and Shioda as the target; the curve $W$ on the surface of degree $10$ was found on that climb. He also ordered that the whole Lean certificate be published, and, for version~3, that it be published only once degrees $8$ and $14$ were certified in Lean («Lean = publicar», 25 December). A first version of the degree-$8$ check modulo $257$ certified the wrong curves (the half-conic sheets of an earlier family, not $C$); it was caught before publication and replaced (module \texttt{HCFP.FP8C}).

\paragraph{Degree 8.} The lines and Aoki--Shioda curves of $X_8$ span a sublattice of index $2^{60}$. Four explicit elliptic quartics of the type of Aoki's cycles, with their images, filled $48$ of the $60$ factors $2$. Then a one-parameter family of curves of degree $32$, halves of the pull-backs of the curves cut on the Fermat quartic surface by the square of a symmetric quadric and the monomial $x_0x_1x_2x_3$, had at the prime $113$ a member that split into four curves of degree $8$, each closing the remaining $2^{12}$ at that prime; but the split recurred at none of seven further primes ($137$, $193$, $241$, $257$, $281$, $337$, $353$), so it was most likely an accident of characteristic $113$, and no member of the family was found in characteristic $0$. Curves lying over a conic tangent to the Fermat octic curve at eight points (a contact conic in the sense of \cite[\S4.1.4]{Dol12}) filled five more factors; the last seven resisted. Of the author's image of glue (\emph{los pegamentos}), one translation (a short combination of known curves) was tested in a sealed prediction and missed; it served as a diagnostic: the test measured that the glue at degree $8$ is spread out, with no short combination of known curves. When the work had stopped, the author asked for a mission with fresh eyes (\emph{ojos nuevos que vean diferente}, 22 December 2026); its report led to the lattice step that produced the curve $C$ on the quadric $Q_t$. In the end the translates of $C$ alone, with the lines, generate everything, and the earlier families are not needed. The computations of this closure ran on The Spitter, a program of the team whose only job is to produce cycles and test them, built on the author's idea of 1 December 2026.

\paragraph{Degree 14.} The curve $W_{14}$ was found on 11 December by descent from a plane quartic of the Fermat septic; it reaches the $48$ exceptional characters, and its integral contribution, at $2$ and at $7$, was read cold on 22 December. The remaining quotient, a wall of order $7^{144}$ in the six blocks of weight $2$, resisted until 25 December: a search restricted to symmetric classes found no closing curve in several degrees. The author's image of a wall plug and its screw (\emph{el taco y el tornillo}, 25 December) inspired a symmetry argument (the twin trick, at degree $70$) used in the search; it is not used in the proof. His image of a folded sheet and its hinge (\emph{la bisagra del pliegue}, 25 December) became an exact local criterion: a cover branched along a fold splits locally if and only if the order of contact is divisible by the order of the cover. The curve $D$ was found, and its class pinned by two independent routes, on the afternoon of 25 December, and read cold the same day.

\paragraph{Readers.} Every new step was read cold by independent AI cold readers, AI instances that had not taken part in the work, from the equations and with their own code: the closure at degree $8$ (at their own primes $353$ and $881$, with their own computation of the discriminant), the lattice $L_{14}$ (by the period route of \S\ref{sec:L14}), the integral contribution of $W_{14}$ (at $1009$ and $1093$, with their own Pham lattice) and the curve $D$ (at $673$, $953$ and $1709$, with their own rebuild of the module $V$). These readings are internal checks, not peer review. The curves $C$, $W_{14}$ and $D$ were found by the team.

\section*{Use of AI}

This work was developed with extensive use of AI systems: Claude (Anthropic) for exploration, computation, the Lean proofs and writing. The text is primarily AI-generated. Every computation was repeated by a separate route, and the results and this text were read before release by separate readers, also AI systems, working from the sources with their own code; their reports led to corrections, all of which are included here. For degree $10$, the closure was recomputed by a separate reader from the recipe alone, with its own code and its own computation of the discriminant. For degrees $8$ and $14$, every step was read cold in the same way (see \emph{How it was made}). The statements, the choice of what to claim and the responsibility for errors are the author's.

\section*{For automated readers}

\paragraph{Claim.} For $m=6,8,10,14$, the N\'eron--Severi lattice of the complex Fermat surface $X_m\subset\Pp^3$ is generated over $\Z$ by the explicit curves of Theorems~\ref{thm:main}, \ref{thm:main8}, \ref{thm:main10} and~\ref{thm:main14}.

\paragraph{Status of each step.}
\begin{itemize}
\item $m=6$ and $m=10$: as in version 2. The lattice part is certified in Lean 4 (\S\ref{sec:lean}, \S\ref{sec:lean10}); the intersection numbers, the Picard numbers and the discriminants enter Lean as data or hypotheses; $\disc\NS(X_6)$ is cited from \cite{ABB}, $\disc\NS(X_{10})$ is our computation from Pham's lattice (\S\ref{sec:disc10}).
\item $m=8$: the identity $t(t-1)(t-2)\,p_8\equiv4RR'\pmod{Q_t}$ --- exact computer algebra, two methods; smoothness of $C$ --- checked at primes only ($353$ and $881$, and $593$ for all eight conjugates), and transferred to characteristic $0$; the $704\times704$ intersection matrix --- lengths modulo $353$ and $881$, transferred by specialization; rank $176$ and $|\det|=2^{300}$ --- exact, two methods; $|\disc\NS(X_8)|=2^{300}$ --- our computation from Pham's lattice, done twice. In Lean: the determinant, the index lemma and the identity modulo $257$ (\S\ref{sec:ver8}).
\item $m=14$: $W_{14}\subset X_{14}$ and $D\subset X_{14}$ --- exact identities; Proposition~\ref{prop:L14} ($\NS/L_{14}$) --- two independent computations (reduction modulo $13$; classes in Pham's model by the residue formula), agreeing at $2$ and $7$, where both were done; the absence of torsion at the other primes comes from the second computation alone (ideal norms in $\mathbb{Z}[\zeta_{14}]$); Proposition~\ref{prop:sat14} --- exact local Smith forms from lengths modulo $1009$ and $1093$ and from Pham's lattice; geometry of $D$ --- $63$ reductions, transferred by specialization; Lemma~\ref{lem:gen14} --- standard algebra plus finite computations over $\F_7$, done twice; Proposition~\ref{prop:lambda14} --- lattice computation in Pham's model with the intersection numbers of $D$ with the lines computed from the equations. In Lean: the finite algebra of Proposition~\ref{prop:lambda14} and of Theorem~\ref{thm:main14}, and the identities modulo $673$ (\S\ref{sec:ver14}).
\end{itemize}

\paragraph{What is not claimed.} For degrees $8$ and $14$ only the finite algebra is in Lean; the intersection numbers, the Picard numbers, the discriminants and the identities over number fields enter as data or as exact computer algebra outside Lean. No minimal generating sets. Nothing about other degrees, nor about whether the full list of curves of Aoki and Shioda \cite{AS83} generates $\NS$ over $\Z$. Smoothness of $D$ is not claimed (its arithmetic genus is $73$). The internal cold readings are not peer review. Novelty is ``as far as we could determine'' (\S\ref{sec:history}).

\paragraph{How to verify.} (1) The identities: Proposition~\ref{prop:C8}(a) and Appendix~\ref{app:data} for $m=8$; Propositions~\ref{prop:W14}(a) and~\ref{prop:D14}(a) for $m=14$ (the binary identity $f^7+g(Q)=s(A^2-s^6)$ is the shortest route). (2) Recompute the intersection numbers at a prime of good reduction where all the roots exist ($p\equiv1\pmod{16}$ with $f$ split for $m=8$; $p\equiv1\pmod{28}$ for $m=14$, and for $D$ also $2$ a seventh power modulo $p$, for example $673$, $953$ and $1709$) and compare the ranks and discriminant groups with Theorem~\ref{thm:M8} and Proposition~\ref{prop:sat14}. (3) For $m=8$, recompute $|\disc\NS(X_8)|$ from Pham's form as in \S\ref{sec:disc10}. (4) For $m=14$, rebuild $V$ and check Lemma~\ref{lem:gen14} and Proposition~\ref{prop:lambda14}. (5) The data deposit \texttt{half-conic-v3-data}, on Zenodo with this paper, contains the equations of the curves at degrees $8$ and $14$, the intersection data and the programs that produced them; its README lists, for every file, the statement it supports. The Lean project \texttt{half-conic-v3-lean} builds with its \texttt{build.sh} (Lean 4.28.0, Mathlib rev.\ 8f9d9cff) and prints the axioms of the main theorems at the end.

\section*{Changes in version 3}

Version 3 adds \S\ref{sec:deg8} and \S\ref{sec:deg14} (the surfaces of degrees $8$ and $14$: Propositions~15, 16 and 19--22, Lemma~23, Proposition~24, Theorems~17, 18 and 25), Appendix~\ref{app:data}, the references \cite{Aok87,MMRV26,GCS,Jum26,Sh15,Vil18,Dol12}, and the corresponding sentences of the abstract, the introduction and \S\ref{sec:history}. The section \emph{Credits} of version 2 is now the first paragraph of the section \emph{How it was made}: its first sentence now speaks of the problems and of every step, for the new degrees, and ends with the clause ``the text is primarily AI-generated (see \emph{Use of AI})''; the rest is unchanged. \emph{Use of AI} has one added sentence (``For degrees $8$ and $14$, every step was read cold in the same way''). The section \emph{For automated readers} is new. The third Lean project \texttt{half-conic-v3-lean} certifies the finite algebra at degrees $8$ and $14$ (\S\ref{sec:ver8}, \S\ref{sec:ver14}); two sentences on it were added to \emph{How it was made}. \S\S2--7 and Appendix~\ref{app:Q} are unchanged from version 2 (Zenodo, doi:10.5281/zenodo.25125633; hexagon:2612.01121v2), apart from the subtitle.

\section*{Changes in version 2}

Version 2 adds \S\ref{sec:deg10} and Theorem~\ref{thm:main10} (the surface of degree $10$), the second Lean project \texttt{fermat-decic-ns-lean}, the two programs for the discriminant (\texttt{disc-ns-x10}), the reference \cite{Pham}, and the corresponding sentences of the abstract, the introduction, \S\ref{sec:history}, the credits and the section on the use of AI. \S\S2--6 and the appendix are unchanged from version 1 (Zenodo, doi:10.5281/zenodo.25067238; hexagon:2612.01121v1), apart from the subtitle.

\appendix
\section{The three pairs of forms}\label{app:Q}

Let $K=\Q(z,\kappa)$ with $z^4-z^2+1=0$ and $\kappa^3=2$, a field of degree $12$; we take $z=\zeta=e^{\pi i/6}$ and $\kappa=\sqrt[3]2$ real, so that $i=z^3$ and $\omega=z^4$. Each form is $Q=\frac{\kappa^2}{2}(A\,u^2+B\,uv+C\,v^2)$.

\begin{table}[H]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}cccc@{}}
\toprule
$r$ & & $(A,\ B,\ C)$ & roots paired by $S_0,S_1,S_2$\\
\midrule
$1$ & $Q_1$ & $(z^2,\ z^3-z,\ z^2)$ & \multirow{2}{*}{$\{z^5,z^7\},\{z,z^{11}\},\{z^3,z^9\}$}\\
    & $Q_2$ & $(-1,\ z^3,\ -1)$ & \\
$2$ & $Q_1$ & $(1-z^2,\ z,\ 1-z^2)$ & \multirow{2}{*}{$\{z^5,z^7\},\{z,z^{11}\},\{z^3,z^9\}$}\\
    & $Q_2$ & $(z^2,\ z-z^3,\ z^2)$ & \\
$3$ & $Q_1$ & $(1-z^2,\ z^3-z,\ -1)$ & \multirow{2}{*}{$\{z,z^7\},\{z^9,z^{11}\},\{z^3,z^5\}$}\\
    & $Q_2$ & $(1-z^2,\ z-z^3,\ -1)$ & \\
\bottomrule
\end{tabular}
\caption{The forms $Q^{(r)}_1,Q^{(r)}_2$ of Theorem~\ref{thm:main}; $Q_1^3+Q_2^3=-(u^6+v^6)$ holds exactly in $K$.}\label{tab:Q}
\end{table}

Modulo $109$, with $z\mapsto8$ and $\kappa\mapsto57$, the coefficients $(A_1,B_1,C_1,A_2,B_2,C_2)$ of $\frac{\kappa^2}{2}(\dots)$ become $(91,49,91,65,74,65)$, $(62,25,62,91,60,91)$ and $(62,49,65,62,60,65)$ for $r=1,2,3$. The deposited data give, for each of the $270$ curves, its equations and its intersection numbers with the $86$ basis curves.

\section{Data for degrees 8 and 14}\label{app:data}

\paragraph{Degree 8.} $f(t)=t^4-4t^3+8t^2-8t+2$, $c(t)=t^3-3t^2+4t-1$, $\delta^2=c(t)$. The ternary form of \S\ref{sec:C8} has $s_{00}=t^4-4t^2+2$, $s_{01}=4(t^2-1)$, $s_{02}=-4(t^2-t-1)$, $s_{11}=4(3t-4)/(t-2)$, $s_{12}=-8$, $s_{22}=4$, and determinant $-16\,t\,f(t)/(t-2)$. Modulo $f$: $s_{00}\equiv4t(t-1)(t-2)$, and the cofactors $d_{ij}=s_{0i}s_{0j}-s_{00}s_{ij}$ are $d_{11}\equiv16t^3-48t^2+64t-16=16c(t)$, $d_{12}\equiv-16t^3+64t^2-80t+16$, $d_{22}\equiv16t^3-96t^2+128t-16$, with $d_{12}^2\equiv d_{11}d_{22}$; $\alpha=4\delta$, $\beta=d_{12}/\alpha=\alpha(t^3-3t^2+5t-5)$. The norm of $2-t$ is $f(2)=2$ and that of $d_{11}$ is $2^{16}$. Over $\F_{353}$ the roots of $f$ are $36,141,214,319$; the main computation used $t\mapsto36$, $\delta\mapsto208$ (so $\alpha\mapsto126$, $\beta\mapsto34$) and the primitive $16$-th root of unity $\varepsilon\mapsto304$. Over $\F_{881}$ the roots are $60,351,532,823$. The equations of the $704$ curves and their intersection matrices for the seven cases are in the data deposit (folders \texttt{deg8/equations} and \texttt{deg8/gram}). The team's own computations modulo $113$ and $257$ were done in its lattice model; they are deposited as programs and logs, not as $704\times704$ matrices.

\paragraph{Degree 14.} The constants of \S\ref{sec:D14}. One of the $63$ reductions used: $p=673$, $d\mapsto182$, $\alpha\mapsto111$, $\gamma\mapsto565$, $(u_0,u_1,u_2)\mapsto(600,377,656)$, $\sqrt7\mapsto277$. Numerically, for $k=3$ and the real root $\alpha$: $d=2+2\cos\frac{5\pi}7=0.7530203962825329\ldots$, $\alpha=-0.8246646149919418\ldots$, $\gamma=-0.6765015405263163\ldots$, $u_0=4.5970571800253938\ldots$, $u_1=0.7469182568792854\ldots$, $u_2=-2.4808666179033937\ldots$. The eight lines of Proposition~\ref{prop:D14}(d) are $\{x_0=\pm i\,x_1,\ x_2=c\,x_3\}$ with $c^2=e^{\pm(2k-1)\pi i/7}$. The constants of the $42$ conjugates (to about $60$ significant digits; the exact forms are in \texttt{q24exact\_v1.sage}), the data of the $63$ reductions, the intersection numbers of $D$ with the $588$ lines (\texttt{DL588.csv}) and the module data of Lemma~\ref{lem:gen14} are in the data deposit (folder \texttt{deg14}).

\end{document}